\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,xcolor,tikz}
\usepackage[margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{enumitem,microtype,pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{RGB}{0,86,129}

\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{moment}{Moment Theorem}
\newtheorem*{wider}{Theorem}
\numberwithin{equation}{section}
\newcommand{\Sd}{\mathbb S^{d}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{E}
\newcommand{\J}{\mathcal J}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ds}{\,d\sigma}
\newcommand{\dnu}{\,d\nu}

\title[A sphere in a linear field]{The sharp logarithmic Sobolev inequality\\ for a sphere in a linear field}
\author{Tyler Pugachev}
\email{ty.pugachev@aprioric.org}
\date{21 December 2026}

\begin{document}
\begin{abstract}
Let $\nu$ be the probability on the unit sphere $\Sd$ with density proportional to $e^{\kappa z}$, where $z$ is height, $d\ge1$ and $\kappa\ge0$. We prove that the optimal $\rho$ in $\rho\operatorname{Ent}_\nu(f^2)\le2\int|\nabla f|^2\,d\nu$ is $d$ for every $\kappa$, as conjectured by Eriksson and Demin. For $\kappa>0$ equality holds exactly for the constants and the multiples of $e^{-\kappa z}$. The proof compares the differences of a minimiser across two perpendicular mirrors, and extends to some nonlinear height fields. We also prove quadratic stability, with the leading constants in weak and strong fields, and a sharp remainder at zero field.

For $N$ spins in $\mathbb S^{n-1}$ whose energy is affine in each spin, let $b$ be the operator norm of the matrix of interaction strengths. If $b<n$, the logarithmic Sobolev constant is at least $(n-1)(1-b/n)$ for every $N$ and all outer fields, and this uniform bound is sharp. In strong outer fields a second bound allows larger pair couplings. The main theorem, quadratic stability and the spin bounds are verified in Lean~4 with Mathlib.
\end{abstract}
\maketitle

\section{The question and the idea}

A magnetic field makes a spin more likely to point north. Does it also make the spin forget its initial distribution faster? The distinction matters in a system of interacting spins. Even with all its neighbours held fixed, a single spin can feel a field of almost any strength. To pass from one spin to many we need a rate that works for every such field.

On the unit sphere $\Sd\subset\R^{d+1}$ let $z(\xi)=\xi_0$ and let $\sigma$ be normalized surface area. A point moves at random on the sphere while a constant field of strength $\kappa\ge0$ pulls it upwards: it follows the diffusion with generator $\Delta+\kappa\nabla z\cdot\nabla$. Its equilibrium is the von Mises--Fisher law
\[
 d\nu=Z(\kappa)^{-1}e^{\kappa z}\ds,\qquad Z(k)=\int e^{kz}\ds .
\]
For initial laws of finite relative entropy, how fast does that entropy decay? Let $\rho$ be the largest constant in the logarithmic Sobolev inequality
\[
 \rho\,\Ent_\nu(f^2)\le2\int\abs{\nabla f}^2\dnu,\qquad\Ent_\nu(F)=\int F\log F\dnu-\int F\dnu\,\log\int F\dnu .
\]
Here $f$ is real, $\nabla f$ is the weak tangential gradient, $F\ge0$ and $0\log0=0$. For every probability density $F_0$ of finite entropy relative to $\nu$ the optimal uniform estimate is $\Ent_\nu(F_t)\le e^{-2\rho t}\Ent_\nu(F_0)$, by entropy dissipation and differentiation at zero (Section~\ref{sec:use}).

\begin{theorem}\label{thm:main}
Let $d\ge1$ and $\kappa\ge0$. For every $f\in H^1(\Sd)$,
\begin{equation}\label{eq:main}
 d\,\Ent_\nu(f^2)\le2\int\abs{\nabla f}^2\dnu ,
\end{equation}
and the constant $d$ is the best possible. Equality holds exactly when $f=c$ almost everywhere or $f=c\,e^{-\kappa z}$ almost everywhere, for some $c\in\R$. The families coincide at zero field.
\end{theorem}

Without a field $\rho=d$ \cite{MW,DEKL}. On the circle see Weissler \cite{Weissler} and Rothaus \cite{Rothaus}. Ghang, Martin and Waruhiu \cite[Sections~3.1--3.2]{GMW} describe both proofs. Eriksson conjectured the constant and the two positive profiles after the change of density \cite[Conjecture~7.1]{ErikssonA}. See also \cite[Theorem~1.2(d)]{ErikssonB} and \cite[Conjecture~3.2]{Eriksson} for the constant. Demin \cite[Conjecture~1.2]{DeminB} formulated the conjecture with the full equality classification for real functions. He proved the sharp constant on the circle for every field strength \cite[Theorem~1.1]{DeminA}, and in all dimensions for weak and strong fields, $\kappa\le\kappa_0(d)$ and $\kappa\ge K_0(d)$ \cite[Theorem~1.1]{DeminB}. In both results he also classified equality for positive fields.

\emph{Why the constant does not grow with the field.} For $\kappa>0$ start from the opposite equilibrium $F_0=e^{-2\kappa z}$ relative to $\nu$. With $m=\int z\dnu$, symmetry gives entropy $2\kappa m$. Integrating $\Delta z=-dz$ against $\nu$ gives $\kappa\int(1-z^2)\dnu=dm$, so the initial entropy loss per unit time is $4\kappa^2\int(1-z^2)F_0\dnu=4d\kappa m$. Thus $\rho\le d$ \cite[Theorem~3.4(a)]{ErikssonA}, \cite[Proposition~2.1(i)]{DeminB}.

The Bakry--\'Emery tensor is $(d-1+\kappa z)$ times the metric since $\operatorname{Hess}z=-z\,\mathrm{Id}$. Its minimum lies below $d$ even at zero field. Linearization gives only $\rho\le\lambda$ for the spectral gap $\lambda$, which diverges since for large $\kappa$ it is at least $\kappa-C_d\kappa^{2/3}$ \cite[Lemma~3.4]{DeminB}. Figure~\ref{fig:constants} shows all three.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=9.6cm,height=4.5cm,scale only axis,
 axis lines*=left,axis line style={black!55},tick style={black!55},
 tick align=outside,xtick={1,...,6},ytick={0,2,4,6},
 xmin=0,xmax=6,ymin=0,ymax=6.4,clip=false,
 xlabel={Field strength $\kappa$},ylabel={Constant}]
\addplot[black!65,line width=.9pt,no marks] coordinates {
(0.0000,2.000000000) (0.0500,2.000374992) (0.1000,2.001499877) (0.1500,2.003374376) (0.2000,2.005998028)
(0.2500,2.009370186) (0.3000,2.013490018) (0.3500,2.018356505) (0.4000,2.023968445) (0.4500,2.030324451)
(0.5000,2.037422947) (0.5500,2.045262174) (0.6000,2.053840184) (0.6500,2.063154846) (0.7000,2.073203838)
(0.7500,2.083984656) (0.8000,2.095494603) (0.8500,2.107730799) (0.9000,2.120690173) (0.9500,2.134369470)
(1.0000,2.148765241) (1.0500,2.163873855) (1.1000,2.179691487) (1.1500,2.196214127) (1.2000,2.213437576)
(1.2500,2.231357445) (1.3000,2.249969160) (1.3500,2.269267954) (1.4000,2.289248878) (1.4500,2.309906793)
(1.5000,2.331236373) (1.5500,2.353232109) (1.6000,2.375888304) (1.6500,2.399199079) (1.7000,2.423158372)
(1.7500,2.447759942) (1.8000,2.472997364) (1.8500,2.498864041) (1.9000,2.525353195) (1.9500,2.552457879)
(2.0000,2.580170972) (2.0500,2.608485187) (2.1000,2.637393072) (2.1500,2.666887011) (2.2000,2.696959232)
(2.2500,2.727601810) (2.3000,2.758806666) (2.3500,2.790565580) (2.4000,2.822870188) (2.4500,2.855711991)
(2.5000,2.889082362) (2.5500,2.922972547) (2.6000,2.957373676) (2.6500,2.992276765) (2.7000,3.027672726)
(2.7500,3.063552374) (2.8000,3.099906430) (2.8500,3.136725536) (2.9000,3.174000255) (2.9500,3.211721085)
(3.0000,3.249878466) (3.0500,3.288462786) (3.1000,3.327464393) (3.1500,3.366873604) (3.2000,3.406680711)
(3.2500,3.446875994) (3.3000,3.487449730) (3.3500,3.528392200) (3.4000,3.569693701) (3.4500,3.611344556)
(3.5000,3.653335121) (3.5500,3.695655799) (3.6000,3.738297046) (3.6500,3.781249380) (3.7000,3.824503393)
(3.7500,3.868049760) (3.8000,3.911879246) (3.8500,3.955982717) (3.9000,4.000351145) (3.9500,4.044975621)
(4.0000,4.089847359) (4.0500,4.134957705) (4.1000,4.180298143) (4.1500,4.225860305) (4.2000,4.271635974)
(4.2500,4.317617089) (4.3000,4.363795755) (4.3500,4.410164243) (4.4000,4.456714999) (4.4500,4.503440643)
(4.5000,4.550333977) (4.5500,4.597387986) (4.6000,4.644595838) (4.6500,4.691950892) (4.7000,4.739446695)
(4.7500,4.787076984) (4.8000,4.834835685) (4.8500,4.882716918) (4.9000,4.930714991) (4.9500,4.978824405)
(5.0000,5.027039845) (5.0500,5.075356188) (5.1000,5.123768494) (5.1500,5.172272006) (5.2000,5.220862150)
(5.2500,5.269534526) (5.3000,5.318284913) (5.3500,5.367109259) (5.4000,5.416003680) (5.4500,5.464964459)
(5.5000,5.513988036) (5.5500,5.563071010) (5.6000,5.612210131) (5.6500,5.661402297) (5.7000,5.710644550)
(5.7500,5.759934071) (5.8000,5.809268175) (5.8500,5.858644310) (5.9000,5.908060045) (5.9500,5.957513076)
(6.0000,6.007001211)
} node[right=5pt,black] {Spectral gap $\lambda$};
\addplot[ink,line width=1.35pt,no marks] coordinates {(0,2) (6,2)}
 node[right=5pt] {Sharp constant $\rho=2$};
\addplot[black!65,line width=.9pt,no marks] coordinates {(0,1) (1,0)}
 node[above right=4pt,black] {Curvature $1-\kappa$};
\end{axis}
\end{tikzpicture}
\caption{On $\mathbb S^2$ the sharp logarithmic Sobolev constant stays fixed as the spectral gap grows. We computed the gap numerically by Rayleigh--Ritz in spherical harmonics through degree~32. The minimum weighted Ricci curvature is shown only where nonnegative.}\label{fig:constants}
\end{figure}

\subsection*{The idea of the proof}
Fix $\kappa>0$ and normalise $\int f^2\dnu=1$. Write the same probability as $g^2\sigma=f^2\nu$, with $g\ge0$. The linear terms cancel. All that remains of the field in the minimum problem is a reward for large $z^2$. Both poles now play the same role.

Imagine looking at a minimiser in a mirror through the axis. We can put the larger of each reflected pair on the right without changing the cost. The equation then forces a choice throughout the hemisphere. Either the two sides agree everywhere or one side wins everywhere. The same holds for the equator, where symmetry would force equality in the second variation along $z$ and hence a constant minimiser. So we can take the north to win.

Why should the two sides of a vertical mirror agree? If the right side wins, compare its advantage above the equator with its advantage below (Figure~\ref{fig}). The two differences agree on the boundary of a quarter sphere. Inside, strict convexity of $s\log s$ orders the coefficients in their equations. This lets us prove that the northern difference is at least as large as the southern one. Since the northern values are larger to begin with, the difference of their \emph{squares} is strictly larger. Thus $\int zx\,g^2\ds>0$, where $x$ points right. Yet this moment must vanish, since an infinitesimal rotation towards the right cannot improve the minimum.

Only the height remains. The slope of $\log g^2$ is either constant at $\pm\kappa$ or strictly increasing. In the latter case the even part increases above the equator. Comparing the odd difference with the height gives a strictly increasing weighted Wronskian which vanishes at both ends.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth]
 \fill[ink!10] (0,0)--(2.35,0) arc(0:90:2.35)--cycle;
 \draw[black!65,line width=.65pt] (0,0) circle (2.35);
 \draw[black!45] (-2.35,0)--(0,0)--(0,-2.35);
 \draw[ink,line width=1.35pt] (0,2.35)--(0,0)--(2.35,0);
 \draw[->] (0,2.35)--(0,2.89) node[right] {$z$};
 \draw[->] (2.35,0)--(2.89,0) node[below] {$x$};
 \node at (1.42,.42) {$Q$};
 \foreach \y/\leftname/\rightname/\diff in
 {.94/B/A/{A-B},-.94/D/C/{C-D}}{
   \fill (-1.15,\y) circle (1.9pt) node[left=4pt] {$\leftname$};
   \fill (1.15,\y) circle (1.9pt) node[right=4pt] {$\rightname$};
   \draw[->,line width=.9pt] (-.96,\y)--(.96,\y);
   \node[above=3pt,inner sep=2pt] at (.65,\y) {$\diff$};
 }
\end{tikzpicture}
\caption{The two reflections in the $(x,z)$ projection for $d\ge2$. Starting at $A$ in the shaded quarter $Q$, reflect across $x=0$ to reach $B$ and across $z=0$ to reach $C$. Both reflections give $D$. The letters denote values of $g$. The mirror orders give $A>B$, $C>D$, $A>C$ and $B>D$. Step~4 proves $A-B\ge C-D$. On the thick edges the differences agree, both zero on $x=0$ and identical by reflection on $z=0$. In the folded integral $zx$ is positive at $A,D$ and negative at $B,C$.}\label{fig}
\end{figure}

\subsection*{Three further results}
For $\kappa>0$, if $\int f^2\dnu=1$, then $4\int\abs{\nabla f}^2\dnu-2d\,\Ent_\nu(f^2)\ge c(d,\kappa)\,R^2$, where $R$ is the distance in $L^2(\nu)$ from $f$ to the union of the two lines $\{c\}$ and $\{c\,e^{-\kappa z}\}$ (Theorem~\ref{thm:stable}). Proposition~\ref{prop:sharp} gives the leading term of the best constant for weak and for strong fields. At fixed $d$ the best constant tends to $4d\log2$ as $\kappa\to\infty$. The extreme case divides the mass equally between the two lines: its deficit tends to $2d\log2$ and its squared distance to $\frac12$.

For the uniform measure we control the degree-two component of the density. For a probability density $h$ on $\Sd$ with $\sqrt h\in H^1$ and degree-two part $\Pi_2h$,
\[
 4\int\abs{\nabla\sqrt h}^2\ds-2d\int h\log h\ds\ \ge\ \norm{\Pi_2h}_{L^2(\sigma)}^2 ,
\]
and the constant $1$ on the right is the best possible. This is part of the Moment Theorem in Section~\ref{sec:two}.

Theorem~\ref{thm:main} also applies to many spins $s_1,\dots,s_N\in\mathbb S^{n-1}$, if each of them sees the others as a linear field. Let $n\ge2$, and let $B_{ij}$ be the least Lipschitz bound in chordal distance for the field on $s_i$ as $s_j$ alone moves ($i\ne j$), with $B_{ii}=0$. Let $b$ be the operator norm of the matrix $(B_{ij})$. If $b<n$, the logarithmic Sobolev constant of the system is at least $(n-1)(1-\frac bn)$, for every $N$ and in all outer fields. Section~\ref{sec:spins} gives the precise statement (Theorem~\ref{thm:spins}), shows that the bound is sharp in terms of $n$ and $b$, and treats strong outer fields and lattice gauge fields.

Section~\ref{sec:wider} extends the mirror argument to nonlinear height fields and shows why convex nonaffine fields violate the bound even on height tests.

What drew me to this question is that the constant does not depend on the field, while the measure itself changes completely. The paper grew out of a wider project on computations that keep conserved quantities exact. It is the first of a series on sharp inequalities and symmetry, and the next one treats real and complex projective spaces.

\subsection*{Related inequalities and symmetry methods}
The change of unknown in the proof outline, after which the field enters through $\kappa^2z^2$ only, is in \cite[Theorem~3.4(b)]{ErikssonA} and \cite[Proposition~2.1]{DeminB}. Eriksson proved that $\rho\to d$ as $\kappa\to\infty$ \cite[Theorem~1.2(b)]{ErikssonB}, and $\rho\ge d-1$ for $d\ge2$ \cite[Theorem~1.1(ii)]{Eriksson}. For $d\ge2$ Demin reduced the computation of the infimum to functions of two variables \cite[Proposition~2.2]{DeminB}. Cheng, Mao and Zhang \cite[Section~1 and Theorem~3.1]{CMZ} proved a lower bound on the circle that is uniform in the field, without the sharp constant, and credit such bounds for $d\ge2$ to Zhang, Qian and Ma \cite[Theorem~2.1]{ZQM}.

That a minimiser is symmetric in one mirror or strictly ordered by it is standard; for domains in Euclidean space, and under various hypotheses, see \cite[Lemma~2.5]{BWW} and \cite[Proposition~3.14]{VSW} for polarization, and \cite[Lemma~4.2]{GW} for the strict alternatives. Pacella and Weth \cite[proof of Proposition~3.1]{PW} use a single reflection together with convexity of the derivative of the nonlinearity. Maximum principles have also been used to control the sign of mixed derivatives, for exponential preservation under the planar heat equation by Ellis and Newman \cite[Theorem~2.2(iv)]{EN} and for saddle solutions by Cabr\'e \cite[Proposition~1.5]{Cabre}, and to compare increments in the field for spin systems \cite[Theorem~1.3]{Ho}, \cite[Theorem~1.1]{ABBD}. Here we compare the differences of one function across two perpendicular mirrors, and combine the result with the fact that a rotation costs nothing to first order.

\section{The minimum problem}\label{sec:functional}

For $g\in H^1(\Sd)$ with $\int g^2\ds=1$ let
\begin{equation}\label{eq:functional}
 \J(g)=4\int\abs{\nabla g}^2\ds-2d\int g^2\log g^2\ds-\kappa^2\int z^2g^2\ds .
\end{equation}
By homogeneity normalize nonzero $f$ by $\int f^2\dnu=1$. Put $g=f(e^{\kappa z}/Z(\kappa))^{1/2}$, so $g^2\sigma=f^2\nu$. The identity below holds for this signed transform and for $\abs g$, since $|\nabla |g||=|\nabla g|$ almost everywhere. We use $\Delta z=-dz$ and $\abs{\nabla z}^2=1-z^2$. When $f$ is replaced by $g$, an integration by parts shows that the energy $4\int\abs{\nabla f}^2\dnu$ contributes the linear term $-2d\kappa\int zg^2\ds$. The opposite linear term in the entropy contribution cancels it, giving
\begin{equation}\label{eq:J}
 4\int\abs{\nabla f}^2\dnu-2d\,\Ent_\nu(f^2)=\J(g)+\kappa^2-2d\log Z(\kappa) .
\end{equation}
Thus \eqref{eq:main} is equivalent to $\J(g)\ge2d\log Z(\kappa)-\kappa^2$ for all $g\ge0$ with $\int g^2\ds=1$.

For $\kappa>0$ rotation maximizes the second moment along the field at a minimiser, but leaves open whether the density varies on a latitude.

\begin{lemma}\label{lem:basic}
Minimisers $g\ge0$ of $\J$ with $\int g^2\ds=1$ exist. Every one is smooth and positive, and satisfies
\begin{equation}\label{eq:EL}
 -\Delta g=d\,g\log g+V g,\qquad V=c+\tfrac14\kappa^2z^2,\qquad c=\tfrac14\min\J .
\end{equation}
Write $\E$ and $\Var$ for mean and variance with respect to $g^2\sigma$. For every smooth $\eta$,
\begin{equation}\label{eq:stab}
 \E\abs{\nabla\eta}^2\ge d\,\Var\eta .
\end{equation}
For any smooth $P$ the same conclusions hold with potential term $-\int Pg^2\ds$ and $V=c+P/4$.
\end{lemma}
Appendix~\ref{app:basic} proves existence and regularity, including positivity at the logarithmic singularity.
\begin{proof}[Proof of the second variation]
For small $t$ the function $h_t=g^2(1+t(\eta-\E\eta))$ is again a positive probability density. With $u=\eta-\E\eta$, the Fisher integrand is $(1+tu)|\nabla g^2|^2/g^2+2t\nabla g^2\cdot\nabla u+t^2g^2|\nabla u|^2/(1+tu)$. Entropy has second derivative $\E u^2$ at zero and the potential term is affine. Thus $0\le\partial_t^2\J(\sqrt{h_t})|_{t=0}=2(\E\abs{\nabla\eta}^2-d\Var\eta)$.
\end{proof}

\begin{lemma}[One mirror]\label{lem:mirror}
Return to $P=\kappa^2z^2$. Let $R$ be the reflection in the equator $\{z=0\}$, or in a hyperplane through the centre that contains the $z$ axis. Let $g\ge0$ be a minimiser. Then $g\circ R=g$, or $g-g\circ R$ has a strict sign on each of the two open hemispheres.
\end{lemma}
\begin{proof}
These reflections preserve $z^2$, and hence $\J$. On one hemisphere $\mathcal H$ replace $g$ by $\hat g=\max(g,g\circ R)$, and on the other by the minimum. The traces agree on the mirror, so the Sobolev pieces glue. In each pair of mirror points this at most exchanges the two values and the two lengths of the gradient. Hence $\J(\hat g)=\J(g)$, and $\hat g$ and $\hat g\circ R$ are again minimisers. By Lemma~\ref{lem:basic} they are smooth and solve \eqref{eq:EL} \emph{with the same constant $c$}. Their difference on $\mathcal H$ is $w=\abs{g-g\circ R}\ge0$. Both are bounded and bounded away from $0$, so $w$ solves a linear equation $-\Delta w=Uw$ with bounded $U$. By the strong minimum principle applied to $(-\Delta+\norm U_\infty)w\ge0$, $w$ is zero, or positive on all of $\mathcal H$. In the second case $g-g\circ R$ has no zero on $\mathcal H$, which is connected, and so it has one sign.
\end{proof}

\section{A minimiser depends on the height only}\label{sec:axial}

Fix $\kappa>0$ and a nonnegative minimiser $g$.

\subsection*{Step 1: rotations}
Let $x=e\cdot\xi$ be a coordinate of the position $\xi$, where $e$ is a unit vector orthogonal to the $z$ axis. Rotating $g$ does not change the first two terms of $\J$, and the third is $-\kappa^2\E z^2$. So among all rotated copies of $g$, the given one makes $\E z^2$ as large as possible; that is, $\E(v\cdot\xi)^2\le\E z^2$ for every unit vector $v$. The second moments of $d+1$ orthogonal coordinates add up to $1$, so $\E z^2\ge\frac1{d+1}$. And the derivative of $\E(z\cos t+x\sin t)^2$ at $t=0$ vanishes:
\begin{equation}\label{eq:zx}
 \E[zx]=0\qquad\text{for every coordinate $x$ orthogonal to $z$.}
\end{equation}

\subsection*{Step 2: the minimiser is not symmetric in the equator}
Suppose that $g$ is symmetric in the equator. Then $\E z=0$, and \eqref{eq:stab} for $\eta=z$ reads $1-\E z^2\ge d\,\E z^2$. Step~1 gives the reverse inequality, so there is equality. Thus the quadratic form $\E\abs{\nabla\eta}^2-d\Var\eta$, which is never negative, is zero at $\eta=z$. At $\eta=z+th$ it is therefore smallest for $t=0$, and the term linear in $t$ must vanish: $\E[\nabla z\cdot\nabla h]=d\,\E[zh]$ for every smooth $h$. Integrate by parts on the left, with $\Delta z=-dz$. What remains is $\E[h\,\nabla z\cdot\nabla\log g^2]=0$ for every $h$. Hence $\nabla z\cdot\nabla\log g^2=0$, and $g$ is constant along every meridian. All meridians meet at the pole, so $g$ is constant. But a constant does not solve \eqref{eq:EL} when $\kappa>0$.

By Lemma~\ref{lem:mirror}, $g$ is strictly larger on one side of the equator. Replacing $g$ by its mirror image if necessary, we assume that it is larger where $z>0$.

\subsection*{Step 3: four values}
Suppose that $g$ is not a function of $z$ alone. Choose distinct points of equal height with different values of $g$. Their difference is horizontal, and reflection in its orthogonal complement exchanges them. Write $x$ for the coordinate along this normal. By Lemma~\ref{lem:mirror} we may choose the sign of $x$ so that $g$ is strictly larger where $x>0$. Call the two reflections $R_z$ and $R_x$, let $Q=\{z>0,\ x>0\}$, and on $Q$ put
\[
 A=g,\qquad B=g\circ R_x,\qquad C=g\circ R_z,\qquad D=g\circ R_xR_z ,
\]
as in Figure~\ref{fig}. On all of $Q$ we have $A>B$, $C>D$, $A>C$ and $B>D$. If we fold the sphere onto $Q$, the sign of $zx$ at the four points gives
\begin{equation}\label{eq:fold}
 \E[zx]=\int_Qzx\,\bigl(A^2-B^2-C^2+D^2\bigr)\ds=\int_Qzx\,\bigl[(A-B)(A+B)-(C-D)(C+D)\bigr]\ds .
\end{equation}
The four orderings alone do not imply positivity of the integrand. For example, the numbers $3,\,2,\,2.5,\,1$ for $A,B,C,D$ satisfy them, and $A^2-B^2-C^2+D^2=-\frac14$. Since $A+B>C+D$, it suffices to prove $A-B\ge C-D$.

\subsection*{Step 4: the comparison}
We claim that
\begin{equation}\label{eq:compare}
 A-B\ \ge\ C-D\qquad\text{on }Q .
\end{equation}
The secant slopes in the two linear equations are ordered.

\emph{The two equations.} For $a,b>0$ let $L(a,b)$ be the slope of the secant of $s\log s$,
\[
 L(a,b)=\frac{a\log a-b\log b}{a-b}=\int_0^1\bigl(1+\log(ta+(1-t)b)\bigr)\,dt ,
\]
where the integral also defines $L(a,a)$. It increases strictly in $a$ and in $b$, because $s\log s$ is strictly convex. All four functions solve \eqref{eq:EL}, because $V$ does not change under $R_x$ and $R_z$. Hence $w=A-B$ and $v=C-D$, which are positive on $Q$, solve there
\[
 -\Delta w=U_1w,\quad U_1=V+d\,L(A,B),\qquad\qquad-\Delta v=U_2v,\quad U_2=V+d\,L(C,D).
\]
Since $A>C$ and $B>D$, we have $U_1>U_2$. On the face $x=0$ of $Q$ we have $A=B$ and $C=D$, and on the face $z=0$ we have $A=C$ and $B=D$. Together these give $v-w=0$ on the whole boundary of $Q$.

\emph{Ground state identity.} Since $w$ is a positive solution, for every Lipschitz function $\phi$ with compact support in $Q$
\begin{equation}\label{eq:H}
 \int_Q\bigl(\abs{\nabla\phi}^2-U_1\phi^2\bigr)\ds=\int_Qw^2\,\Bigl|\nabla\frac\phi w\Bigr|^2\ds\ \ge\ 0 .
\end{equation}
To see this, put $\phi=w\zeta$. Then $\abs{\nabla\phi}^2=w^2\abs{\nabla\zeta}^2+\nabla w\cdot\nabla(w\zeta^2)$, and the equation for $w$, multiplied by $w\zeta^2$, says that the last term has the integral $\int_QU_1w^2\zeta^2\ds$. The inequality remains true for every Lipschitz function $\phi\ge0$ on $\overline Q$ that vanishes on $\partial Q$: use it for $(\phi-\epsilon)_+$ and let $\epsilon\to0$. The truncations converge in $H^1$ by dominated convergence of their gradients, and $U_1$ is bounded.

\emph{The test.} Take $\phi=(v-w)_+$. Subtract the two equations: $-\Delta(v-w)=U_1(v-w)-(U_1-U_2)\,v$. Multiply by $\phi$ and integrate. There is no boundary term, because $\phi=0$ on $\partial Q$, and the result is
\[
 \int_Q\bigl(\abs{\nabla\phi}^2-U_1\phi^2\bigr)\ds=-\int_Q(U_1-U_2)\,v\,\phi\,\ds .
\]
By \eqref{eq:H} the left side is not negative. The right side is negative unless $\phi=0$. Hence $v\le w$, which is \eqref{eq:compare}.

\subsection*{Step 5: the contradiction}
By \eqref{eq:compare} and $C>D$ we have $A-B\ge C-D>0$. Adding $A>C$ and $B>D$ gives $A+B>C+D>0$. The bracket in \eqref{eq:fold} is therefore positive on $Q$, and $\E[zx]>0$. This contradicts \eqref{eq:zx}. Hence $g$ is a function of $z$ alone.

Nothing in this section needs $d\ge2$. On the circle $Q$ is a quarter arc, and $\partial Q$ consists of two points.

\section{Classification of axial minimisers}\label{sec:one}

Now $\kappa>0$ and $g=g(z)$. Put $W=1-z^2$ and $u=\log g^2$, and let $p=u'(z)$ be the slope.

\emph{The equation for the slope.} In a signed meridian coordinate $r$ at either pole, $g$ is smooth and even, hence smooth in $r^2$ by Taylor expansion to each order. Since $1-\cos r$ has nonzero derivative in $r^2$ at zero, $g$ is smooth in $z$ up to both endpoints, and $p$ has bounded derivatives. For functions of $z$ we have $\Delta u=Wu''-dzu'$. Insert $g=e^{u/2}$ in \eqref{eq:EL} and divide by $g$. This gives
\begin{equation}\label{eq:u}
 Wu''-dzu'+\tfrac12Wu'^2+d\,u+2V=0 .
\end{equation}
Differentiate in $z$. With $m=W^{d/2+1}e^u$ the result can be written in two ways on $-1<z<1$:
\begin{equation}\label{eq:p}
 Wp''+\bigl(Wp-(d+2)z\bigr)p'=z(p^2-\kappa^2),\qquad(mp')'=\frac{mz}W\,(p^2-\kappa^2).
\end{equation}
Integrate first on interior intervals. The fluxes $mp'$, $mGp'+mG^2/(d+2)$ below and the expression differentiated in \eqref{eq:wr} vanish at the poles by boundedness of the profiles and their derivatives.

\subsection*{First bound: \texorpdfstring{$\abs p\le\kappa$}{the slope}}
Let $G=p^2-\kappa^2$. Multiplied by $G$, \eqref{eq:p} gives $(mGp')'=\frac{mz}WG^2+2mp\,p'^2$. The first term on the right changes its sign with $z$. Since $m'=m\bigl(p-\frac{(d+2)z}W\bigr)$, the derivative of $mG^2$ contains the same term with the factor $-(d+2)$. So we add $(mG^2)'/(d+2)$ and obtain
\[
 \Bigl(mGp'+\frac{mG^2}{d+2}\Bigr)'=mp\,\Bigl(2p'^2+\frac{4Gp'+G^2}{d+2}\Bigr)=\frac{mp}{d+2}\Bigl((G+2p')^2+2d\,p'^2\Bigr).
\]
Integrate over a maximal interval on which $p>\kappa$. At its ends $G=0$ or $m=0$, so the left side gives $0$. On the right $mp>0$, and the last bracket is positive, because $G>0$. So there is no such interval. The reflected minimiser has $-p(-z)$ in place of $p(z)$, so also $p\ge-\kappa$.

\subsection*{The slope is constant or increasing}
The bound gives $G\le0$. If $G=0$ at an interior point, then $p=\pm\kappa$ is extremal there, so $p'=0$, and by uniqueness for \eqref{eq:p} $p$ is constant. Otherwise $G<0$ on $(-1,1)$, and \eqref{eq:p} says that $mp'$ increases for $z<0$ and decreases for $z>0$. It vanishes at both poles, so $p'>0$ on $(-1,1)$.

\subsection*{The equator again}
Suppose that $p'>0$. Compare $u$ with its reflection $u(-z)$: let
\[
 h(z)=u(z)-u(-z),\qquad a(z)=\tfrac12\bigl(u(z)+u(-z)\bigr) .
\]
Since $g$ is larger above the equator, $h>0$ for $0<z<1$, and $h(0)=0$. Since $p$ increases, $a'(z)=\frac12\bigl(p(z)-p(-z)\bigr)>0$ for $0<z<1$.

The potential $V$ in \eqref{eq:u} is the same at $z$ and at $-z$. So it drops out if we subtract from \eqref{eq:u} the same equation for the reflected function. The difference of the two squares is $2a'h'$, and the result is
\begin{equation}\label{eq:h}
 Wh''-dzh'+Wa'h'+d\,h=0,\qquad\text{or}\qquad\bigl(W^{d/2}e^ah'\bigr)'=-d\,W^{d/2-1}e^ah .
\end{equation}
Since $\Delta z=-dz$, only the drift $Wa'h'$ distinguishes \eqref{eq:h} from the height equation. Differentiating the weighted Wronskian gives
\begin{equation}\label{eq:wr}
 \Bigl(W^{d/2}e^a\bigl(h-zh'\bigr)\Bigr)'=W^{d/2}e^a\,a'h .
\end{equation}
Indeed, with $P=W^{d/2}e^a$ the derivative is $P'h-z(Ph')'=P(a'-dz/W)h+dzPh/W=Pa'h$. For $0<z<1$ the right side of \eqref{eq:wr} is positive. But the function on the left, $W^{d/2}e^a(h-zh')$, vanishes at $z=0$, because $h(0)=0$, and at the pole $z=1$, because $W=0$ there. This is a contradiction. Hence $p\equiv\kappa$ or $p\equiv-\kappa$.

\subsection*{Conclusion for \texorpdfstring{$\kappa>0$}{a field}}
In the chosen orientation $p=\kappa$, since $h>0$ above the equator. Normalization gives $g^2=e^{\kappa z}/Z(\kappa)$, and reflection supplies the opposite sign. The sign $+$ belongs to $\abs f=1$, for which both sides of \eqref{eq:main} vanish. Thus the minimum of $\J$ is $2d\log Z(\kappa)-\kappa^2$, and \eqref{eq:main} follows from \eqref{eq:J}. By symmetry the sign $-$ gives equality as well, and it belongs to $\abs f=e^{-\kappa z}$. If $f$ gives equality and is not $0$, then so does $\abs f$, so $\abs f$ is a multiple of one of these two functions, hence smooth and positive. Then $s=f/\abs f$ is in $H^1$, and $s^2=1$ gives $\nabla s=0$, so $s$ is constant. Since $e^{-\kappa z}$ gives equality and is not constant, $d$ is the best constant.

\subsection*{Conclusion for \texorpdfstring{$\kappa=0$}{zero field}}
Take a nonnegative minimiser $g$. All mirrors are now permitted. Choose the $z$ axis along the mean of the position under $g^2\sigma$, or in any direction if this mean is $0$. Then every mirror that contains the axis preserves $g$, by Lemma~\ref{lem:mirror}, since a strict order would give the mean a nonzero component transverse to the axis. Hence $g=g(z)$, and the first bound, which holds for $\kappa=0$ too, gives $p=0$. Thus $g=1$, the minimum is zero, and the same sign argument gives only constant extremisers. For $f=1+\epsilon z$ we have $\Ent_\sigma(f^2)=\frac{2\epsilon^2}{d+1}+o(\epsilon^2)$ and $\int\abs{\nabla f}^2\ds=\frac{d\,\epsilon^2}{d+1}$, so $d$ is the best constant. This proves Theorem~\ref{thm:main}. \qed

\section{Other fields depending on height}\label{sec:wider}

Write $V$ now for a smooth function on $[-1,1]$ and put $d\mu=e^{V(z)}d\sigma/Z_V$, with $Z_V=\int e^{V(z)}\ds$. For a trial constant $\rho>0$ put
\[
 W=1-z^2,\qquad B=2(WV''-dzV'+\rho V)+WV'^2 .
\]
\begin{wider}
Let $d\ge1$. Suppose that
\[
 B'(z)\le0,\qquad B'(z)+B'(-z)\le0\qquad(0<z<1),
\]
with the second inequality strict somewhere, or that $\rho=d$ and $B=C-bz^2$ with $b\ge0$. Then $4\int|\nabla f|^2d\mu-2\rho\Ent_\mu(f^2)$ over $f\in H^1$ with $\int f^2d\mu=1$ attains its minimum and every minimiser depends only on $z$. If also $\rho=d$ and $V$ is concave, then $d\Ent_\mu(f^2)\le2\int|\nabla f|^2d\mu$ for all $f\in H^1$.
\end{wider}

\begin{proof}
\emph{The mirrors.}
With $g=f e^{V/2}/\sqrt{Z_V}$, the cross term $-2\nabla(g^2)\cdot\nabla V$ integrates to $2\int g^2\Delta V\ds$. The logarithm shifts by $\log Z_V-V$. Thus in \eqref{eq:functional} replace $d$ by $\rho$ and $-\kappa^2z^2$ by $B$, and in \eqref{eq:J} the additive constant becomes $-2\rho\log Z_V$. For the quadratic alternative $\int g^2\ds=1$ makes $C$ an additive constant. Sections~\ref{sec:axial} and~\ref{sec:one} at $\kappa=\sqrt b$ give the assertion for $g$ and hence for $f$.

Lemma~\ref{lem:basic} applies unchanged with entropy coefficient $\rho$ in place of $d$ throughout its proof and $P=-B$. Take $g$ positive as before, since the sign argument of Section~\ref{sec:one} still applies. In Section~\ref{sec:axial}, Step~1 now gives $\E[xB'(z)]=0$ by differentiating $\E B(z\cos t+x\sin t)$.

For Step~2 integrate the second sign condition from zero. Then $B(-z)\ge B(z)$ in the north, strictly on an open band. Sorting the larger value north as in Lemma~\ref{lem:mirror} can only lower the cost, so the sorted function $G$ is again a minimiser. On the northern hemisphere $G-G\circ R_z=|g-g\circ R_z|$ satisfies $-\Delta(G-G\circ R_z)=U(G-G\circ R_z)+J$, where $U=c-B(z)/4+\rho L(G,G\circ R_z)$ with the secant slope of Step~4 and $J=(B(-z)-B(z))(G\circ R_z)/4$. $J$ is nonnegative and positive somewhere. The strong minimum principle gives strict order throughout. The original difference has constant sign by connectedness. A southern preference would have made sorting strictly decrease the cost.

Vertical mirrors preserve $B$, so Step~3 is unchanged, with $H$ denoting the value called $B$ in Figure~\ref{fig}. In Step~4 the difference $U_1-U_2$ becomes $\rho[L(A,H)-L(C,D)]+(B(-z)-B(z))/4>0$. The ground state identity and test give $A-H\ge C-D$ as before. Thus $P_1=A^2-H^2>P_2=C^2-D^2>0$. In Step~5 folding gives
\[
 0=\E[xB'(z)]=\int_Q x\big[(P_1-P_2)B'(z)+P_2(B'(z)+B'(-z))\big]\ds<0 ,
\]
since the integrand is nonpositive and strictly negative on a band. This proves axiality.

\emph{Localization on an interval.}
In place of the slope argument of Section~\ref{sec:one} we use Theorem~\ref{thm:main} on shorter intervals. We first prove the precise reduction to exponential weights.
Compare Fradelizi and Gu\'edon \cite[Theorems~1 and~2]{FG} on localization and Marsiglietti and Melbourne \cite[Theorem~2.10]{MM} on discrete extreme points, both for a half-space constraint.

Let $T,F,V$ be continuous on a nondegenerate compact interval $I$, with $V$ concave. For a probability $\pi$ write $\pi T=\int T\,d\pi$. Suppose $\pi T=0$ implies $\pi F\le0$ for every point mass and every law proportional to $e^{kz}dz$ on any nondegenerate subinterval, $k\in\R$. We claim the same for the law $\pi$ proportional to $e^Vdz$ on $I$.

Divide $I$ into $n$ equal cells of length $h$ with centres $z_i$. Assign masses proportional to $e^{V(z_i)}$. Their means of $T,F$ tend to $\pi T,\pi F$ by Riemann sums. Keep the \emph{actual} sampled mean of $T$ fixed. Among probability vectors $p$ with this mean impose
\[
 p_j^{l-i}\ge p_i^{l-j}p_l^{j-i}\qquad(i<j<l).
\]
These closed conditions say that the positive sites are consecutive and the logarithms there have nonincreasing successive differences, by taking adjacent triples and conversely averaging slopes. The sampled vector qualifies. On this compact set maximise the mean of $F$, and among maximisers maximise $\sum p_i^2$.

The positive masses must form a geometric progression. Otherwise at some interior site $j$ the adjacent inequality is strict. On the support the three vectors $1,i,(i-j)_+$ are independent by their successive differences. With only two homogeneous linear constraints we can choose a nonzero combination $u_i$ with $\sum p_i u_i=\sum p_i u_i T(z_i)=0$. Replace the masses by $p_i(1\pm\epsilon u_i)$, keeping zeros fixed. For small $\epsilon>0$ both factors are positive and affine on each side including $j$, hence log-concave there by arithmetic and geometric means. Multiply the adjacent inequalities for the factors and the masses away from $j$. At $j$ strictness persists by continuity. Both vectors therefore qualify. Their average is $p$, so both maximise the linear objective, whereas their average squared norm exceeds that of $p$ by $\epsilon^2\sum p_i^2u_i^2$. This contradicts the second choice.

On the union of the positive cells put the probability proportional to $e^{kz}dz$ with $e^{kh}$ the common ratio (take $k=0$ for one cell). Translation by $h$ multiplies each cell integral by exactly this ratio. Thus each cell has mass $p_i$, and replacing its centre by this distribution changes either mean by at most the oscillation of the test at distances $\le h$, uniformly in $k$.

Pass to a subsequence on which the two outer endpoints converge and $k$ converges in the extended real line. Coalescing endpoints give a point mass. For distinct limits and finite slope the integrals converge by uniform convergence of the exponentials and convergence of the endpoints. For $k\to+\infty$ the mass at distance at least $\delta>0$ from the right endpoint is at most $e^{-k\delta}$, by translating that part $\delta$ to the right. Reflection treats $k\to-\infty$. For either infinite limit, split each mean at distance $\delta$ and let $\delta\downarrow0$ to get the limiting endpoint value by continuity. Thus the limiting test law has $T$ mean zero if $\pi T=0$, and $F$ mean at least $\pi F$ since the sampled vector was feasible on every grid. This proves the claim.

\emph{The height inequality.}
Take $\rho=d$. It suffices to test a smooth height minimiser by attainment, axiality, the pole argument of Section~\ref{sec:one} and homogeneity. The uniform height law $\gamma$ has density proportional to $w=W^{d/2-1}$ by $z=\cos r$ and the area factor $\sin^{d-1}r$. On a compact interval inside $(-1,1)$ normalise $f$ so that $f^2$ has mean one for $we^Vdz$ normalised there. Take
\[
 T=w(f^2-1),\qquad F=w(df^2\log f^2-2Wf'^2).
\]
At a zero of $T$ we have $F\le0$. Here $Wf'^2$ is the squared gradient since $|\nabla z|^2=W$. For an exponential segment with zero $T$ mean, $f^2$ again has mean one under the corresponding conditional tilt of $\gamma$. Extend $f$ constantly on each side. Theorem~\ref{thm:main} (reflect for negative slope) applies to this Lipschitz extension. Its energy equals the segment probability times the conditional energy. Its entropy dominates the same fraction of the conditional entropy, since the difference is the entropy of the three conditional means of $f^2$, nonnegative by Jensen. Hence the segment has nonpositive $F$ mean. Localization gives the conditional inequality for $V$. Undo the normalisation and exhaust $(-1,1)$. Boundedness of $f,f'$ and integrability of $w$ give convergence of all terms.
\end{proof}

\emph{A penalty for polar alignment.}
For a spin pulled north, penalise large absolute height a little more in the south. Take $V=z+a(-z^2+z^3/(d+3))$ for small $a>0$. Then $V''=a(-2+6z/(d+3))<0$. At $\rho=d$ expansion gives the odd part of $B$ as $-4adz/(d+3)-12a^2Wz^3/(d+3)$. Its derivative is strictly negative for small $a$, uniformly in $z$. The even part is $W$ plus an even polynomial with coefficients $O_d(a)$, so its derivative is $z(-2+O_d(a))$. Both signs follow. Concavity alone would allow $V=-az^2$ with $a>0$. Then $\mu(z^2)$ decreases from $1/(d+1)$ since its derivative is $-\Var_\mu(z^2)$. Each transverse coordinate $x$ thus has $\mu(x^2)>1/(d+1)$ by symmetry and trace, contradicting $d\mu(x^2)\le1-\mu(x^2)$ from linearisation at constants.

\emph{The convex obstruction.}
For convex $V$ the bound with $d$ holds only for affine fields, even on height tests. Indeed write $P$ for the height law under $\mu$ and $P_t,\gamma_t$ for extra tilts by $e^{tz}$. Choose $k\in\R$ minimising $P(e^{-2kz})/\gamma(e^{-kz})^2$. The ratio diverges at both ends since $P\ge c\gamma$ for some $c>0$ and $\gamma(e^{tz})$ is comparable to $e^{|t|}|t|^{-d/2}$ for large $|t|$ (integrate $e^{-|t|s}s^{d/2-1}$ on the favoured half with $s=1-|z|$, the opposite half contributing at most one). The logarithmic derivative is $-2P_{-2k}z+2\gamma_{-k}z$, giving equal means for $R=P_{-2k}$ and $S=\gamma_{-k}$.

If $V$ is nonaffine, $dR/dS$ is a nonconstant convex function proportional to $e^{V-kz}$. Equal mass and mean force its difference from one to have signs $+,-,+$, since a single change is excluded by integration against the linear factor vanishing there. Subtract from $\phi$ the line joining its values at the crossings. The line integrates equally under both laws and the remainder has the same signs as $dR/dS-1$, giving $R\phi>S\phi$ for every strictly convex $\phi$. For $k=0$ this gives $Pz=0$ and $Pz^2>1/(d+1)$, contradicting $dPz^2\le PW$ from testing $1+\epsilon z$ to second order. Otherwise take $f=e^{-kz}$. Since $f^2P/P(f^2)=R$ and $1/P(f^2)=R(e^{2kz})$, twice the energy and the entropy divided by $P(f^2)$ are respectively
\[
 2k^2 R W,\qquad -2k R z+\log R(e^{2kz}) .
\]
Replacing $R$ by $S$ gives equality by Theorem~\ref{thm:main} at field $k$. Returning to $R$ strictly lowers the first quantity and raises the second.

\emph{Remark on spherical suspensions.}
For $d\ge2$ take a closed connected Riemannian link $Y$ with normalised volume. Assume that rearranging any real Lipschitz slice by decreasing quantiles on concentric caps of the unit $\mathbb S^{d-1}$ gives an $H^1$ function of no greater Dirichlet energy, both volumes normalised. Use the completed metric $dr^2+\sin^2r\,ds_Y^2$, $0<r<\pi$, law proportional to $e^{V(\cos r)}\sin^{d-1}r\,dr$ times link probability, and the closure on Lipschitz functions of the integrated energy $f_r^2+\sin^{-2}r|\nabla_Y f|^2$. Then the theorem of Section~\ref{sec:wider} holds with $z=\cos r$, as does Theorem~\ref{thm:main} including equality.

Appendix~\ref{app:susp} proves the assertion by sorting the slices about a common pole.

\section{How far from equality}\label{sec:stable}

Let $\kappa>0$. For $f\in H^1(\Sd)$ with $\int f^2\dnu=1$ let
\[
 D(f)=4\int\abs{\nabla f}^2\dnu-2d\,\Ent_\nu(f^2)\ \ge\ 0 ,
\]
and let $R(f)$ be the distance in $L^2(\nu)$ from $f$ to the union of the two lines $\{c\}$ and $\{c\,e^{-\kappa z}\}$, $c\in\R$.

\begin{theorem}\label{thm:stable}
Let $d\ge1$ and $\kappa>0$. There is a number $c(d,\kappa)>0$ such that $D(f)\ge c(d,\kappa)\,R(f)^2$ for all $f\in H^1(\Sd)$ with $\int f^2\dnu=1$. The power $2$ cannot be replaced by a smaller one.
\end{theorem}

Write $k=\kappa$, $n=d+1$ and $W=1-z^2$. For uniform stability see \cite{BDS,Frank}, and for the strict second variation at the opposite equilibrium see \cite[Theorem~1.2(a)]{ErikssonB}.

\begin{lemma}\label{lem:gap}
For $\kappa\ne0$ the spectral gap $\lambda$ of $\nu$, the smallest positive eigenvalue of $-\Delta-\kappa\nabla z\cdot\nabla$, is larger than $d$. For negative fields use the same density with $Z(-\kappa)=Z(\kappa)$.
\end{lemma}
This lemma is due to Demin \cite[Theorem~1.4]{DeminB}. See also Eriksson \cite[Theorem~1]{ErikssonD}. We give a proof because the explicit bound below uses its identity.
\begin{proof}
In this lemma set $n=d+2$, $W=1-z^2$ and $\mathcal L\phi=W\phi''+(\kappa W-nz)\phi'$ for smooth functions $\phi$ on $[-1,1]$. With $\omega=W^{n/2-1}e^{\kappa z}$ we have $\omega\mathcal L\phi=(W\omega\phi')'$. If $a\in\{1,2\}$, $\phi\ne0$ and $-\mathcal L\phi+a\kappa z\,\phi=\mu\phi$, then $\mu>0$. Let $t=\frac an$, so $0<t<1$, and $H=e^{-t\kappa z}$. Then
\begin{equation}\label{eq:ground}
 -\mathcal LH+a\kappa z\,H=t(1-t)\kappa^2\,W\,H .
\end{equation}
Write $\phi=H\psi$, multiply the equation for $\phi$ by $\omega\phi$ and integrate by parts. The boundary terms vanish since $W\omega=W^{n/2}e^{\kappa z}$ vanishes at both ends and $\phi,H,1/H$ are smooth there. With \eqref{eq:ground} this gives
\[
 \mu\int_{-1}^1\phi^2\omega\,dz=\int_{-1}^1W\bigl(\psi'^2+t(1-t)\kappa^2\psi^2\bigr)H^2\omega\,dz>0 .
\]
Now let $h$ be an eigenfunction for $\lambda$. We can average it over the group $\mathrm O(d)$ that acts on the coordinates orthogonal to $z$. (For $d=1$ this takes the even part in $x$.) Averaging commutes with the generator by invariance. If the result is not zero, we may assume that $h=h(z)$, and then $Wh''+(\kappa W-dz)h'=-\lambda h$. Differentiate: $\phi=h'\ne0$ satisfies $-\mathcal L\phi+2\kappa z\,\phi=(\lambda-d)\phi$. Hence $\lambda>d$.

Otherwise the mean of $h$ over every latitude is zero. If $d=1$, then $h$ is odd in $x$, hence $h=x\,\phi(z)$. If $d\ge2$, write the points of the sphere as $(z,\sqrt W\,\theta)$ with $\theta\in\mathbb S^{d-1}$ and expand $h$ in orthonormal spherical harmonics $Y$ of $\theta$. A term $b(z)Y(\theta)$ of degree $l\ge1$ contributes
\[
 \int\Bigl(W\,b'^2+\frac{l(l+d-2)}W\,b^2\Bigr)\dnu\qquad\text{and}\qquad\int b^2\,\dnu
\]
to the energy and to the variance. Here $\nu$ denotes the height marginal and $Y$ has unit norm for uniform probability. Parseval gives finite radial and angular energies for each term. Subtracting the constant pole value before projection gives $b=O(\sqrt W)$ by smoothness. Thus each term extends in $H^1$ even after replacing $Y$ by a normalized harmonic of degree one. Indeed, a cutoff on a cap of radius $2\epsilon$ with gradient $O(1/\epsilon)$ costs $O(\epsilon^d)$ in squared cutoff-gradient energy, and the original energy on the cap tends to zero.

Each nonzero term has mean zero and quotient at least $\lambda$, hence exactly $\lambda$ by summation. For $l>1$ the replacement would strictly lower angular energy at fixed radial energy and variance. Choose a single degree-one component. It attains the gap, hence is a smooth eigenfunction $x\,\phi(z)$ for a horizontal coordinate $x$. In either case the restriction to the meridian along $x$ is smooth and odd in $x$ near either pole. Dividing by $x$ gives a smooth even function, hence smooth in $x^2=1-z^2$. Since $\nabla x\cdot\nabla z=-xz$ and $\Delta x=-dx$, the equation for $h$ is $-\mathcal L\phi+\kappa z\,\phi=(\lambda-d)\phi$, and again $\lambda>d$.
\end{proof}

\begin{proposition}\label{prop:sharp}
Let $c_*(d,k)$ be the best constant in Theorem~\ref{thm:stable}, the infimum of $D/R^2$ over $R>0$. Put
\[
 y_d=\bigl(\sqrt{2-2/d}-1\bigr)_+,\qquad \gamma_d=\frac{d(1+y_d^2)+2y_d}{1+y_d} .
\]
Then
\begin{equation}\label{eq:sharp}
 c_*(d,k)\sim\frac{2\gamma_d\,k^2}{(d+2)(d+3)}\quad(k/\sqrt n\to0),\qquad
 c_*(d,k)\to4d\log2\quad(k\to\infty,\ d\text{ fixed}).
\end{equation}
\end{proposition}
The first limit is uniform in $d$ and includes growing dimension at fixed field. For $d\le2$ we have $\gamma_d=d$, and $\gamma_d/d$ decreases to $2\sqrt2-2$ as $d\to\infty$. The proof is in Appendix~\ref{app:sharp}.

The gap in Lemma~\ref{lem:gap} can be made explicit. Writing $N=d+2$ and using the notation of the lemma with $N$ in place of its $n$, we have
\[
 \lambda-d\ge\delta:=\frac{(N-1)k^2}{N(N+1+k)} .
\]
Indeed, with $d\rho=H^2\omega\,dz$ put $I=\int\psi^2d\rho$, $J=\int W\psi^2d\rho$ and $Q=\int W\psi'^2d\rho$. Integrating the derivative of $zWH^2\omega\psi^2$ gives
\[
 NI=(N+1)J+(1-2t)k\int zW\psi^2d\rho+2\int zW\psi\psi'd\rho .
\]
Since $|1-2t|\le1-2/N$, the bound $2|\psi\psi'|\le(2k/N)\psi^2+N\psi'^2/(2k)$ gives $NI\le(N+1+k)J+NQ/(2k)$. Put $c_0=(N-1)k^2/N^2$, so that $t(1-t)\kappa^2\ge c_0$ and $c_0N/(2k)\le N+1+k$. The ground state identity then gives $(\lambda-d)I\ge Q+c_0J\ge Nc_0I/(N+1+k)$.

\begin{proof}[Proof of Theorem~\ref{thm:stable}]
Use the signed $g$ of \eqref{eq:J}. Write $e_a=\exp(a\cdot\xi/2)/\sqrt{Z(|a|)}$ for $a\in\R^n$, $K=k(1,0,\ldots,0)$ and $D_a(g)$ for the deficit in \eqref{eq:J} with field $a$ after rotation, so $D_K(g)=D(f)$ and $D_a=D_{-a}$. Distance is now measured in uniform $L^2$ to the lines of $e_{\pm K}$.

\emph{Lower bounds.} At either line the second variation on the orthogonal complement is controlled by $\lambda-d$. To see why this gives a genuine neighbourhood, change to the corresponding tilted law and write the unit function as $m+w$, where $m$ is its mean. As $\|w\|_{H^1}\to0$, its entropy is $2\int w^2+o(\|w\|_{H^1}^2)$. Indeed $m^2=1-\int w^2$, and the Taylor remainder after the quadratic term for $x^2\log x^2$ at $m$ is bounded by $C|w|^{2+\alpha}$ for small $\alpha>0$, by Taylor near $\pm1$ and growth elsewhere. Use Sobolev embedding. The gap absorbs the error since $\int|\nabla w|^2-d\int w^2\ge(1-d/\lambda)\int|\nabla w|^2$, and the squared distance to the chosen line is $\int w^2$.

Away from the lines a sequence with $D/R^2\to0$ would have $D\to0$. The compactness argument of Lemma~\ref{lem:basic} gives a minimising limit and convergence of entropies, hence convergence of energies and strong $H^1$ convergence. Theorem~\ref{thm:main} puts the limit on one of the lines, a contradiction. This use of compactness follows Bianchi and Egnell \cite{BE}.

To track the lower bound as the lines merge, first match the constant and linear harmonics of $g$ by a multiple of $e_a$. Higher harmonics have a gap of their own. The remaining cost measures how far $aa^{\mathsf T}$ is from $KK^{\mathsf T}$, which treats the two signs equally. For large fields, split the mass between the poles. Mixing costs binary entropy, so a small deficit puts almost all the mass near one pole, where the growing gap takes over. Appendix~\ref{app:sharp} carries this out with the leading constants. Proposition~\ref{prop:explicit} in Appendix~\ref{app:constant} gives an evaluable constant for every field.

\emph{Power and upper bounds.}
Put $m=(\log Z)'$ and $p(t)=m(\sqrt t)/\sqrt t$ with $p(0)=1/n$. Integrating $(y^dm(y))'=y^d(1-m(y)^2)$ gives $p(t)=1/n-\int_0^1 x^d m(x\sqrt t)^2\,dx$.
For normalized $1+\varepsilon z$ the second line stays away and Taylor expansion gives $R^2\sim\varepsilon^2m'(k)$ and
\[
 \lim_{\varepsilon\to0}\frac{D}{R^2}
 =4d\left(\frac{m(k)}{k m'(k)}-1\right).
\]
The limit is finite and $R\to0$, so no power below $2$ is possible. For small $k$ this trial has the right order in $k$ and not the best constant: the limit is asymptotic to $8dk^2/[n(n+2)]$, by $m(y)/y\sim1/n$, $m'(y)\sim1/n$ and $-p'(k^2)\sim1/[n^2(n+2)]$.

As $k\to\infty$ at fixed $d$ an equal mixture is better. Take $g=\sqrt{(e_K^2+e_{-K}^2)/2}$. Convexity of Fisher information by Cauchy--Schwarz and entropy loss at most $\log2$ under mixing give $D_K(g)\le2d\log2$. Indeed each component density is at most twice the mixture. Both projections tend to $1/\sqrt2$ by bounding $g$ between $e_{\pm K}/\sqrt2$ and $(e_K+e_{-K})/\sqrt2$, since $\int e_Ke_{-K}\ds=1/Z(k)\to0$. Thus $\limsup_{k\to\infty}c_*(d,k)\le4d\log2$.
\end{proof}
\section{Without a field: the Moment Theorem}\label{sec:two}

Let $h$ be a probability density on $\Sd$ with $\sqrt h\in H^1$. Apply Theorem~\ref{thm:main} at zero field to $f=\sqrt h$. Its \emph{deficit} is
\[
 \mathcal D(h)=4\int\abs{\nabla\sqrt h}^2\ds-2d\int h\log h\ds .
\]
Let $\Pi_2h$ be the part of $h$ (not of $\sqrt h$) in the spherical harmonics of degree two. It is defined by finitely many integrals of $h$ against bounded functions, so $h$ need not be in $L^2$. Put $n=d+1$ and $c_n=\frac{n(n+2)}2$, and write $\xi\in\R^n$ for the position on the sphere. Let $\lambda_1\ge\dots\ge\lambda_n$ be the eigenvalues of the matrix $M=\int\xi\xi^{\mathsf T}h\ds$ of second moments. Their sum is $1$, so the last $d$ of them have the mean $\bar\lambda=\frac{1-\lambda_1}d$.

\begin{moment}
For every such $h$,
\begin{equation}\label{eq:two}
 \mathcal D(h)\ \ge\ \norm{\Pi_2h}_{L^2(\sigma)}^2 ,
\end{equation}
and the constant $1$ is the best possible. Equality holds only for $h=1$. More precisely,
\begin{equation}\label{eq:matrix}
 \mathcal D(h)\ \ge\ S_d(\lambda_1)+c_n\sum_{i=2}^n(\lambda_i-\bar\lambda)^2,\qquad S_d(l)=\sup_{k\ge0}\bigl\{2d\log Z(k)-k^2(1-l)\bigr\},
\end{equation}
with equality in \eqref{eq:matrix} exactly for the densities $e^{a\cdot\xi}/Z(\abs a)$, $a\in\R^n$.
\end{moment}

The right side of \eqref{eq:two} does \emph{not} control the distance of $h$ to the uniform density: it vanishes for $h=1+az$, $0<\abs a\le1$, while $\mathcal D(h)>0$.

\emph{Axial and transverse moments.} For smooth positive densities and $d\ge2$, Demin \cite[Theorem~1.3]{DeminB} bounds $\mathcal D(h)$ from below by an explicit function of the second moment along one axis, which is not sharp. The sharp bound for an axial second moment $l\ge1/n$ is equivalent to \eqref{eq:main} for all fields, as Eriksson \cite[Theorem~1.2(d)]{ErikssonB}, \cite[Theorem~1.4(i) and (16)]{Eriksson} and Demin \cite[Section~7]{DeminB} observed. The second term in \eqref{eq:matrix} measures the spread of the transverse eigenvalues. Brigati, Dolbeault and Simonov \cite[Theorems~1 and~3]{BDS} give a gradient remainder when $\sqrt h$ has no first harmonic and, in their Theorem~3, separate its first harmonic from the higher modes. For the Sobolev inequalities with exponents $2<q<2^*$ and $d\ge2$, a remainder of fourth order is due to Frank \cite[Theorem~2]{Frank}. Here $2^*=\frac{2d}{d-2}$ for $d>2$ and $2^*=\infty$ for $d=2$.

Fix an eigenframe of the original moment matrix and subtract from $\mathcal D$ a supporting affine functional of the diagonal moments. Unless the spectrum is uniform the resulting quadratic field is strictly strongest along one axis, even at a tie. The mirror argument then gives the transverse symmetries needed for a stronger inequality on each latitude.

\subsection*{One axis}
Let $e$ be a unit vector. By \eqref{eq:J}, Theorem~\ref{thm:main} says that for every $k\ge0$
\begin{equation}\label{eq:axis}
 \mathcal D(h)\ge2d\log Z(k)-k^2\Bigl(1-\int(e\cdot\xi)^2h\ds\Bigr),
\end{equation}
with equality only for $h=e^{\pm ke\cdot\xi}/Z(k)$. Let $m(k)=(\log Z)'(k)$, the mean height for the field $k$. Here $m'=\Var_{\nu_k}z$ and $m(k)>0$ for $k>0$ by pairing $z$ with $-z$. An integration by parts gives $d\,m(k)=k\bigl(1-m'(k)-m(k)^2\bigr)$, so $\bigl(k^dm(k)\bigr)'=k^d\bigl(1-m(k)^2\bigr)$. The right side is at most $k^d$, so $0\le m(k)\le\frac kn$. With this, the right side is at least $k^d(1-\frac{k^2}{n^2})$. For $k>0$ both bounds are strict after integration, and
\begin{equation}\label{eq:mean}
 \frac kn-\frac{k^3}{n^2(n+2)}<m(k)<\frac kn .
\end{equation}
Let $\frac1n<l<1$ and $\delta=l-\frac1n$, and write $B_l(k)=2d\log Z(k)-k^2(1-l)$ for the bracket in \eqref{eq:matrix}. It tends to $-\infty$ as $k\to\infty$, because $\log Z(k)\le k$. If we integrate \eqref{eq:mean}, we find for $k>0$
\[
 B_l(k)>\delta\,k^2-\frac{d\,k^4}{2n^2(n+2)} .
\]
At $k^2=2c_n\frac{n\delta}d$ the right side is largest, and this gives
\begin{equation}\label{eq:quad}
 S_d(l)>c_n\,\frac{n\delta^2}d .
\end{equation}
In particular the supremum in $S_d(l)$ is attained at some $k_*>0$. There the derivative vanishes, so $l=1-d\,m(k_*)/k_*$, and the lower bound in \eqref{eq:mean} gives
\begin{equation}\label{eq:slope}
 k_*^2>2c_n\,\frac{n\delta}d .
\end{equation}
As a supremum of affine functions of $l$, $S_d$ is convex, and the one with $k=k_*$ touches it at $l$. This gives a supporting slope $k_*^2$.

The following parametrisation evaluates $S_d$ without a supremum. For $k>0$ the function $l(k)=1-dm(k)/k$ increases strictly from $1/n$ to $1$, and $S_d(l(k))=2d\log Z(k)-dkm(k)$. Indeed $l(k)$ is the second height moment under the weight $\cosh(kz)$, with positive derivative $\operatorname{Cov}(z^2,z\tanh(kz))$ under that weight since both factors increase strictly with $|z|$ (average the product of differences on independent copies). The endpoint follows from $m\le1$ and the derivative of the objective is $2k(l-l(k))$.
\subsection*{A quadratic field}
Let $\xi_1,\dots,\xi_n$ be the coordinates in an orthonormal frame, and let $a_1,\dots,a_n$ be real numbers such that $a_1>a_i$ for all $i\ge2$. Minimise $\mathcal D(h)-\sum_ia_i\int\xi_i^2h\ds$ over the probability densities $h=g^2$ with $g\ge0$. This is the problem of Section~\ref{sec:functional} with $\sum a_i\xi_i^2$ in place of $\kappa^2z^2$, so Lemma~\ref{lem:basic} applies. We follow Section~\ref{sec:axial} with $z=\xi_1$. The reflections in the hyperplanes $\{\xi_i=0\}$ preserve the potential, so Lemma~\ref{lem:mirror} holds for them, with the same proof. In Step~1 we rotate in the plane of $\xi_1$ and $\xi_i$. Up to a constant the pair contributes $(a_1-a_i)\E(\xi_1\cos t+\xi_i\sin t)^2$ to the potential mean. Maximizing it gives again $\E\xi_1^2\ge\E\xi_i^2$ and $\E[\xi_1\xi_i]=0$, hence $\E\xi_1^2\ge\frac1n$. Step~2 shows that $g$ is not symmetric in $\{\xi_1=0\}$, because the potential is not constant. Steps~3 to~5 with $x=\xi_i$ show that \emph{$g$ is even in $\xi_i$, for each $i\ge2$}.

The matrix $M$ of a minimiser is therefore diagonal. Let $l_i=\E\xi_i^2$ and $\bar l=\frac{1-l_1}d$. Then $l_1\ge\frac1n$, and since $\E\xi_i=0$ for $i\ge2$, \eqref{eq:stab} with $\eta=\xi_i$ gives $l_i\le\frac1n$. We claim that for a minimiser
\begin{equation}\label{eq:lat}
 \mathcal D(h)\ge S_d(l_1)+c_n\sum_{i\ge2}(l_i-\bar l)^2,\quad\text{strictly if the sum is not zero.}
\end{equation}

\subsection*{The latitudes}
For $d=1$ the sum has a single term, which is $0$, and \eqref{eq:lat} follows from \eqref{eq:axis}. Let $d\ge2$. Write $\xi=(z,\sqrt W\,\theta)$ with $W=1-z^2$ and $\theta=(\theta_2,\dots,\theta_n)\in\mathbb S^{d-1}$. Integrals without a measure are now over $\mathbb S^{d-1}$ with its uniform probability measure. Let $r(z)=\int h$ be the mean of $h$ on the latitude, and $p_z=h/r(z)$, which is a probability density on $\mathbb S^{d-1}$. Write $\E_z$ for expectation under the height marginal of $h\sigma$. Rotation averaging makes $r$ a smooth positive axial density on the original sphere. We have $\int h\log h\ds=\int r\log r\ds+\E_z\int p_z\log p_z$. The metric gives $\abs{\nabla\log h}^2=W(\partial_z\log h)^2+W^{-1}\abs{\nabla_\theta\log h}^2$. Expand the first square with $\log h=\log r+\log p_z$. The mixed term has the mean $0$, because $\int\partial_zp_z=0$. Dropping the nonnegative term $\E_z[W\int(\partial_z\log p_z)^2p_z]$ gives
\[
 \mathcal D(h)\ge \mathcal D(r)+\E_z\Bigl[\frac{i(p_z)}W-2d\int p_z\log p_z\Bigr],\qquad i(p)=\int\frac{\abs{\nabla p}^2}p .
\]
By \eqref{eq:axis}, $\mathcal D(r)\ge S_d(l_1)$. Now $p_z(-\theta)=p_z(\theta)$, since $g$ is even in all $\xi_i$, $i\ge2$. For such densities $i(p)\ge2\alpha\int p\log p$ with $\alpha=(d-1)(d+2)^2/d^2$. For $d\ge3$ here is a proof of the estimate of Dolbeault, Esteban and Loss \cite[(5.5) and Theorem~5.6]{DEL}. Put $D=d-1$, $\alpha=D(D+3)^2/(D+1)^2$. Minimize $\int|\nabla u|^2-(\alpha/2)\Ent(u^2)$ among even unit functions on $\mathbb S^D$, taking the absolute value. Lemma~\ref{lem:basic}'s existence and positivity proof applies verbatim with the entropy coefficient changed. The equation holds against all tests by averaging with the antipodal image. Put $u=v^\beta$, $\beta=(D+2)/(D+1)$. Dividing the equation by $\beta v^{\beta-1}$ gives $\Delta v+(\beta-1)|\nabla v|^2/v+\alpha v\log v+cv=0$ for a constant $c$. Test by $\Delta v+|\nabla v|^2/v$. The constant term drops out and integration by parts leaves, with $A,C,Q$ from the trace estimate on page~\pageref{tracecalc} evaluated at $v$,
\[
 (\alpha-D)\int|\nabla v|^2=A+\beta C+(\beta-1)Q
 \ge (1-\gamma^2)A+(\sqrt Q-\gamma\sqrt A)^2,\qquad
 \gamma=\frac{D-1}{D+1}.
\]
Evenness gives $A\ge(D+2)\int|\nabla v|^2$ by the degree-two eigenvalue $2(D+1)$, and $(1-\gamma^2)(D+2)=\alpha-D$. Thus equality holds. If nonconstant, $v$ is a constant plus a quadratic harmonic, with nonzero traceless Hessian somewhere. Equality in the tensor Cauchy--Schwarz step forces the traceless Hessian to be a constant multiple of the traceless gradient square divided by $v$ everywhere. At a maximum and a minimum it must vanish. For $v=c_0+\xi^{\mathsf T}B\xi$ this says that the restriction of $B$ to each of the two tangent spaces is scalar, since the Hessian is twice that restriction minus a scalar matrix. In an eigenbasis omitting first a largest and then a smallest eigenvector this forces all eigenvalues equal since $D+1\ge3$. Thus the minimum is zero. Applying the result to $\sqrt p$ proves the assertion.
For $d=2$ write $p(\varphi)=P(2\varphi)$ with $P$ of period $2\pi$. Entropy is unchanged and $i(p)=4i(P)$, so the circle inequality gives $\alpha=4$. The number $\alpha$ is larger than $d$, and $W\le1$. Thus the last mean is at least $(1-\frac d\alpha)\E_z[i(p_z)/W]$.

It remains to bound $i(p)$ from below using the second moments $m_i=\int\theta_i^2p$. An integration by parts gives $\int\theta_i\nabla\theta_i\cdot\nabla p=d\,m_i-1$. By the Cauchy--Schwarz inequality for $\theta_i\sqrt p$ and $\nabla\theta_i\cdot\nabla p/\sqrt p$, and since $\sum_i(\nabla\theta_i\cdot v)^2=\abs v^2$ for tangent vectors $v$, we get $i(p)\ge\sum_{i\ge2}(d\,m_i-1)^2/m_i$. Now use the inequality again, for the mean over the height: with the factors $(d\,m_i-1)/\sqrt{Wm_i}$ and $W^{3/2}\sqrt{m_i}$, where $m_i$ belongs to $p_z$,
\[
 \E_z\Bigl[\frac{i(p_z)}W\Bigr]\ge\sum_{i\ge2}\frac{\bigl(\E_z[W(d\,m_i-1)]\bigr)^2}{\E_z[W^3m_i]}\ge n\,d^2\sum_{i\ge2}(l_i-\bar l)^2 .
\]
For the last step, $l_i=\E_z[Wm_i]$ and $\E_z W=1-l_1=d\,\bar l$, so the numerator is $d^2(l_i-\bar l)^2$, and $\E_z[W^3m_i]\le l_i\le\frac1n$. For $d\ge3$ the constant $(1-\frac d\alpha)nd^2$ is larger than $c_n$: this is the inequality $5d^4-6d^3-17d^2+4d+12>0$, which is true because $5d^2-6d-17\ge10$.

For $d=2$ the same estimate gives $6$, short of $c_3=15/2$. Write $\theta=(\cos\varphi,\sin\varphi)$ and $\beta_z=\int p_z\cos2\varphi=m_2-m_3$. At fixed $z$ put $p=p_z$, $a_j=\int\sqrt p\,e^{-ij\varphi}$ and $v=\sum_{j\in\mathbb Z}|a_j|e^{ij\varphi}$. Smoothness gives absolute convergence, and $|a_{-j}|=|a_j|$ makes $v$ real. Parseval gives $\norm v_2=1$ and $4\norm{v'}_2^2=i(p)$. Since $\widehat{v^2}(k)=\sum_j|a_j||a_{k-j}|\ge|\widehat p(k)|$, modes two and four give
\[
 |\beta_z|\le\int v^2\cos2\varphi,\qquad \int v^2\sin^22\varphi=\tfrac12(1-\widehat{v^2}(4))\le\tfrac12 .
\]
Periodic integration by parts gives $\int v^2\cos2\varphi=-\int vv'\sin2\varphi\le\norm{v'}_2/\sqrt2$. Thus $i(p)\ge8\beta_z^2$.

By Cauchy--Schwarz, $(\E_z[W\beta_z])^2\le\E_z[\beta_z^2/W]\E_z[W^3]$. Since $1-d/\alpha=1/2$, $\E_z[W\beta_z]=l_2-l_3$ and $\E_z[W^3]\le1$, the latitudes contribute at least $4\E_z[\beta_z^2/W]\ge4(l_2-l_3)^2=8\sum_{i=2}^3(l_i-\bar l)^2$. As $8>15/2$, this proves \eqref{eq:lat}.

\subsection*{Every density}
Let $h$ be given, and take the frame of the eigenvectors of its matrix $M$. If $\lambda_1=\frac1n$, all eigenvalues are equal, and the right side of \eqref{eq:matrix} is $0$, because $S_d(\frac1n)=0$ by \eqref{eq:mean}. Then $\mathcal D(h)\ge0$, with equality only for $h=1$. Let $\lambda_1>\frac1n$. Also $\lambda_1<1$, because $h\sigma$ has no mass at points. Let $k_*$ belong to $l=\lambda_1$ as above. Take
\[
 a_1=k_*^2,\qquad a_i=2c_n(\lambda_i-\bar\lambda)\quad(i\ge2).
\]
Since $\frac nd(\lambda_1-\frac1n)=\lambda_1-\bar\lambda$, \eqref{eq:slope} says $a_1>2c_n(\lambda_1-\bar\lambda)\ge a_i$. Hence $a_1>a_i$ for all $i\ge2$, even if $\lambda_1=\lambda_2$, and \eqref{eq:lat} holds for the minimisers that belong to $a$. The right side of \eqref{eq:lat} is a convex function $\mathcal G(l_1,\dots,l_n)$, and $a$ is the slope of a supporting plane at $\lambda=(\lambda_i)$. On the trace-one plane the transverse derivative is $2c_n\sum_{i\ge2}(\lambda_i-\bar\lambda)\,dl_i$ since the deviations sum to zero. The first coordinate stays fixed even at a tie. Let $h_*$ be a minimiser for this $a$, with moments $l$. Then
\[
 \mathcal D(h)-a\cdot\lambda\ \ge\ \mathcal D(h_*)-a\cdot l\ \ge\ \mathcal G(l)-a\cdot l\ \ge\ \mathcal G(\lambda)-a\cdot\lambda ,
\]
by the choice of $h_*$, by \eqref{eq:lat}, and by the supporting plane. This is \eqref{eq:matrix}. If there is equality, $h$ is itself a minimiser, so the sum in \eqref{eq:lat} vanishes, $\mathcal D(h)=S_d(\lambda_1)$, and by \eqref{eq:axis} for the first eigenvector $e$, $h=e^{\pm k_*e\cdot\xi}/Z(k_*)$. Conversely, let $h=e^{ke\cdot\xi}/Z(k)$ with $k>0$. Its moment along $e$ is $1-d\,m(k)/k>\frac1n$ by \eqref{eq:mean}, so it is $\lambda_1$; the other eigenvalues are equal, and there is equality in \eqref{eq:axis}, hence in \eqref{eq:matrix}.

\subsection*{The part of degree two}
In the frame of the eigenvectors $\int\xi_i\xi_jh\ds=0$ for $i\ne j$. With $\int\xi_i^2\xi_j^2\ds=\frac{1+2\delta_{ij}}{n(n+2)}$ this gives $\Pi_2h=c_n\,\xi^{\mathsf T}(M-\frac1n\mathrm{Id})\xi$. Indeed, testing against $\xi^{\mathsf T}A\xi$ for traceless symmetric $A$ gives $\operatorname{tr}(AM)$ on both sides by the fourth moments and sign symmetry. These quadratics span degree two. Thus
\[
 \norm{\Pi_2h}_{L^2(\sigma)}^2=c_n\sum_i\bigl(\lambda_i-\tfrac1n\bigr)^2=c_n\,\frac nd\bigl(\lambda_1-\tfrac1n\bigr)^2+c_n\sum_{i\ge2}(\lambda_i-\bar\lambda)^2 .
\]
So \eqref{eq:two} follows from \eqref{eq:matrix} and \eqref{eq:quad}. The inequality \eqref{eq:quad} is strict, so equality in \eqref{eq:two} requires $\lambda_1=\frac1n$, and then $h=1$. For $h=e^{kz}/Z(k)$ with $k\to0$ we have $\log Z(k)=\frac{k^2}{2n}-\frac{k^4}{4n^2(n+2)}+O(k^6)$ by analyticity and the moments $\E_\sigma z^2=1/n$, $\E_\sigma z^4=3/[n(n+2)]$. Thus $\lambda_1-1/n=dk^2/[n^2(n+2)]+O(k^4)$, the transverse sum vanishes and $\mathcal D=2d\log Z-dkm(k)$ by axial equality. Both sides of \eqref{eq:two} are $\frac{d\,k^4}{2n^2(n+2)}+O(k^6)$. This proves sharpness. \qed

\section{Consequences for one spin}\label{sec:use}

\begin{corollary}[Relaxation]
Let $F_t$ be the density with respect to $\nu$ of the diffusion with generator $\Delta+\kappa\nabla z\cdot\nabla$, and let $\Ent_\nu(F_0)<\infty$. Then $\Ent_\nu(F_t)\le e^{-2dt}\,\Ent_\nu(F_0)$ for all $t\ge0$, for every field $\kappa$, and $2d$ is the largest rate for which this holds.
\end{corollary}
\begin{proof}
For $0<\tau<t$, elliptic heat kernel smoothing and positivity give a smooth positive $F_\tau$, with entropy bounded by the initial entropy by Jensen and invariance. Integration by parts and \eqref{eq:main} give $\partial_t\Ent_\nu(F_t)=-4\int\abs{\nabla\sqrt{F_t}}^2\dnu\le-2d\,\Ent_\nu(F_t)$. Integrate from $\tau$ and let $\tau\downarrow0$. A larger rate would give a larger loss of entropy at $t=0$ from every smooth positive start other than equilibrium. For $\kappa>0$ the start $F_0=e^{-2\kappa z}$ loses exactly $2d\,\Ent_\nu(F_0)$. For $\kappa=0$ the quotient of loss and entropy at $F_0=1+\epsilon z$ tends to $2d$ as $\epsilon\to0$.
\end{proof}

\subsection*{Exponents in a nonzero field}
For smooth real $f$ and finite $q\ge1$, $q\ne2$, consider the inequality
\begin{equation}\label{eq:q}
 \frac d{q-2}\Bigl[\Bigl(\int\abs f^q\dnu\Bigr)^{2/q}-\int f^2\dnu\Bigr]\le\int\abs{\nabla f}^2\dnu .
\end{equation}
As $q\to2$ it becomes \eqref{eq:main}. Without a field it is known for $2<q\le\frac{2d}{d-2}$ if $d\ge3$, and for all finite $q>2$ if $d=2$; see \cite[(1), Theorem~1 and the discussion following it]{DEKL} for the range and the earlier proofs of Bidaut-V\'eron and V\'eron and of Beckner.

\begin{corollary}[Exponents]\label{cor:q}
For $1\le q<2$ the inequality \eqref{eq:q} holds for all $\kappa\ge0$ and all $f\in H^1(\Sd)$. For every finite $q>2$ and every $\kappa>0$ it is false.
\end{corollary}
\begin{proof}
Lei, Li, Wu and Wu \cite[Theorem~1.2]{LLWW} proved that a logarithmic Sobolev inequality for a symmetric diffusion implies these inequalities for $1\le q<2$, with the same constant. We apply this to $\abs f$ and the energy $\int\abs{\nabla f}^2\dnu$, and the first part follows from Theorem~\ref{thm:main}. The generator is $e^{-\kappa z}\operatorname{div}(e^{\kappa z}\nabla)$, so the form is conservative and symmetric. Smooth approximation in $H^1$ suffices since the norms converge.

Let $q>2$ and $\kappa>0$. We choose $f=e^{-2\kappa z/q}$, so that $f^q\nu$ is the equilibrium for the opposite field, and show that \eqref{eq:q} would put a strictly convex function below one of its tangents. Let $r=1-\frac4q$, so that $\abs r<1$. The function $Z(k)=\int e^{kz}\ds$ is even, and we write it as $Z(k)=A(k^2)$. Then $\int f^q\dnu=Z(-\kappa)/Z(\kappa)=1$ and $Z(\kappa)\int f^2\dnu=A(r^2\kappa^2)$. An integration by parts gives $\int(1-z^2)e^{kz}\ds=d\,Z'(k)/k=2d\,A'(k^2)$, by continuity also at $k=0$. With $k=r\kappa$ this says $Z(\kappa)\int\abs{\nabla f}^2\dnu=\frac{8d\kappa^2}{q^2}A'(r^2\kappa^2)$, also for $q=4$, where $r=0$. Since $1-r^2=\frac{8(q-2)}{q^2}$, the inequality \eqref{eq:q} for this $f$ says
\[
 A(\kappa^2)\le A(r^2\kappa^2)+(1-r^2)\kappa^2\,A'(r^2\kappa^2).
\]
But $A(t)=\sum_j\frac{t^j}{(2j)!}\int z^{2j}\ds$ is strictly convex for $t\ge0$, and $\kappa^2\ne r^2\kappa^2$. Strict convexity contradicts this tangent bound.
\end{proof}
More quantitatively, for this test the excess of the left side over the right side of \eqref{eq:q} is at least $8d(q-2)\kappa^4/[q^4(d+1)(d+3)Z(\kappa)]$, by retaining the quadratic term of $A$ in the tangent error.
Demin \cite[Proposition~2.4(b)]{DeminB} used $e^{-\kappa z}$ in strong fields. Choosing the exponent $-2\kappa z/q$ gives failure for every $\kappa>0$.

\subsection*{Flocking}
In the homogeneous Vicsek model (see \cite[(3)--(6) and Section~3.1]{FL} for the equation and its free energy), particles with velocities on $\mathbb S^{n-1}$ align with their mean velocity and are disturbed by noise of strength $\mathsf D$. The density $f_t$ has at each time a local equilibrium $M_t$, a von Mises--Fisher law with a field proportional to the mean velocity. Eriksson \cite[Theorem~1.3]{Eriksson} bounds, for smooth positive solutions, the dissipation of the free energy from below by a multiple of the relative entropy of $f_t$ with respect to $M_t$, uniformly in the strength of the alignment. Applying Theorem~\ref{thm:main} to $\sqrt{f_t/M_t}$ at fixed $t$ gives
\[
 \mathsf D\int f_t|\nabla\log(f_t/M_t)|^2\ds\ge2\mathsf D(n-1)\int f_t\log(f_t/M_t)\ds .
\]
This compares dissipation with instantaneous entropy. The factor in Eriksson's Theorem~1.3 was $2\mathsf D(n-2)$ for $n\ge3$ and $\frac{\mathsf D}2$ for $n=2$.

\section{Many spins}\label{sec:spins}

Let $s_1,\dots,s_N\in\mathbb S^{n-1}\subset\R^n$, $n\ge2$, and let $\mu$ have a density proportional to $e^H$ with respect to the product of the uniform measures. Assume $H$ is separately affine, so $H=h_i(s_{-i})\cdot s_i+C_i(s_{-i})$ with $s_{-i}$ denoting all other spins. We call this linear in each spin.

Put $B_{ii}=0$, and for $i\ne j$ let $B_{ij}$ be the least number such that moving $s_j$ alone to $s_j'$ changes $h_i$ by at most $B_{ij}\abs{s_j-s_j'}$, whatever the other spins are. Let $b$ be the operator norm on $\ell^2$ of the matrix $B=(B_{ij})$. Evaluating at opposite basis vectors recovers each coefficient by a half-difference, hence it remains separately affine in the other variables. Antipodal pairs realize every chord direction. This matrix is symmetric: when the other spins are fixed, the part of $H$ that contains both $s_i$ and $s_j$ is $s_i^{\mathsf T}Cs_j$ with a matrix $C$ that depends on the other spins, and $B_{ij}$ is the supremum of the norm of $C$, which is also the norm of $C^{\mathsf T}$, over all their positions.

\begin{theorem}\label{thm:spins}
Let $n\ge2$. If $b<n$, then for every smooth $F$
\begin{equation}\label{eq:spins}
 (n-1)\Bigl(1-\frac bn\Bigr)\Ent_\mu(F^2)\le2\int\sum_i\abs{\nabla_iF}^2d\mu .
\end{equation}
For fixed $n,b$ the infimum of the optimal constants over all sizes and all such systems with this norm is $(n-1)\max(1-b/n,0)$.
\end{theorem}

The entropy dissipation argument in Section~\ref{sec:use} applies on the product sphere.

The first example is a pair interaction, $H=\sum_{i<j}\mathsf J_{ij}\,s_i\cdot s_j+\sum_iu_i\cdot s_i$ with outer fields $u_i$ and couplings of any sign. Let $\mathsf J$ be the symmetric matrix of the couplings with diagonal $0$. Then $b$ is the norm $\norm{\abs{\mathsf J}}$ of the matrix $(\abs{\mathsf J_{ij}})$. The equal-coupling example below shows that the uniform bound vanishes at $b=n$.

\subsection*{Pair interactions and spectral criteria}
For pairs in arbitrary fields, Leake and Li \cite[Theorem~5]{LL} proved that the heat bath, which at each step renews one spin chosen at random, has a spectral gap of at least $\frac1N(1-\frac bn)$. Its energy is $\frac1N$ times the sum of the mean conditional variances, and the Poincar\'e inequality of one spin bounds each of these by the conditional energy divided by $n-1$. Thus the diffusion has a spectral gap of at least $(n-1)(1-\frac bn)$. Leake and Li \cite[discussion preceding Theorem~5 and Remark~24]{LL} point to the mean-field phase transition studied by Kirkpatrick and Nawaz for sharpness of the uniform threshold and outline a modified logarithmic Sobolev inequality. For the diffusion in the mean-field model, with $\mathsf J_{ij}=\beta/N$ for $i\ne j$ and without fields, Becker and Menegaki \cite[Theorems~2 and~3]{BM} had shown that the gap is of order $N^{-1/2}$ at $\beta=n$ and $N^{-1}$ for $\beta>n$.

For the entropy, Anari, Koehler and Vuong \cite[Theorems~5 and~8]{AKV} consider pair matrices that are positive semidefinite with constant diagonal, and satisfy a condition on the spectrum. They prove a factorization of entropy and a logarithmic Sobolev inequality for the diffusion, uniformly in $N$ and in the fields. The diagonal is free, since $\abs{s_i}=1$. For $b>0$, with the shift $\mathsf J+b\,\mathrm{Id}$, their Example~6 covers $b<(4^{1/3}-1)\,n\approx0.587\,n$. (If the norm of the shifted matrix is less than $2b$, first add two further spins, coupled to each other with strength $b$ and independent of the system. Restriction to functions of the original spins transfers the inequality back.) Their condition also admits some systems with $b\ge n$. The constant for one spin that enters their estimate can be taken to be $n-1$, by Theorem~\ref{thm:main}. Eriksson has two criteria for pairs \cite[Theorem~1.2(ii)]{Eriksson}. With $n-1$ for one spin, the direct one gives the constant $n-1-b$ for $b<n-1$; that of Theorem~\ref{thm:spins} is larger by $\frac bn$. We use the spectral criterion in Proposition~\ref{prop:signs}.

\subsection*{Reduction to an inequality for the entropy}
Let $\mu_i$ be the conditional law of $s_i$ when the other spins are given, and write $\mu_if$ for the conditional mean of $f$. For $b<n$ and every positive Lipschitz function $f$,
\begin{equation}\label{eq:factor}
 \Bigl(1-\frac bn\Bigr)\Ent_\mu(f)\le\sum_i\int\Ent_{\mu_i}(f)\,d\mu .
\end{equation}
Such an inequality is called \emph{approximate tensorization of entropy}; for discrete systems at high temperature see Caputo, Menz and Tetali \cite[Theorem~2.1]{CMT}. For independent spins $b=0$, and it is the product entropy tensorization inequality.

The bound \eqref{eq:spins} follows. Take $f=F^2+\epsilon$ and let $\epsilon\to0$. Each $\mu_i$ is the law of one spin in the field $h_i$, so $(n-1)\Ent_{\mu_i}(F^2)\le2\int\abs{\nabla_iF}^2d\mu_i$ by Theorem~\ref{thm:main}, with the same constant whatever the other spins do.

We iterate a rescaled version of the nonlinear operator of Caputo and Salez \cite[Section~2, (45) and (50)]{CS}, who use contraction of Lipschitz constants to study an extremal entropy quotient. For $b/n<c<1$ the normalized update $f'\propto\prod_i(\mu_if)^{1/(N-1+c)}$ makes the left side minus the right side of \eqref{eq:factor} nondecreasing with $c$ in place of $b/n$. Convergence to $1$ depends on how each conditional log mean varies with its field.

\subsection*{One spin, tilted by a Lipschitz function}
For $a\in\R^n$ let $\nu_a$ be the law on $\mathbb S^{n-1}$ with density proportional to $e^{a\cdot s}$.

\begin{lemma}\label{lem:tilt}
Let $\abs{g(s)-g(s')}\le L\abs{s-s'}$ on $\mathbb S^{n-1}$. Then the function $a\mapsto\log\nu_a(e^g)$ is Lipschitz on $\R^n$ with the constant $L/n$. That is, its gradient satisfies for \emph{every} field $a$
\[
 \Bigl|\frac{\nu_a(s\,e^g)}{\nu_a(e^g)}-\nu_a(s)\Bigr|\le\frac Ln .
\]
\end{lemma}

The constant cannot be smaller: for $a=0$ and $g(s)=\epsilon\,c\cdot s$ with $\abs c=1$ the difference of the means is $\frac\epsilon nc+O(\epsilon^2)$, because $\nu_0(ss^{\mathsf T})=\frac1n\mathrm{Id}$. Leake and Li \cite[Lemma~25]{LL} proved the lemma to first order in $g$: $\abs{\operatorname{Cov}_{\nu_a}(g,c\cdot s)}\le\frac Ln\abs c$ for every field $a$ and every $c\in\R^n$. (For $n=4$ the sharp constant $\frac14$ is also in Bhattacharjee and Bhattacharya \cite[Theorem~7]{BhBa}. For a strict improvement when $0<\abs a\le4/3$ see Mihajlovic \cite[Theorem~8.1]{Mihajlovic}.) Integrating the covariance bound along a field segment as in \cite[proof of Lemma~23]{LL} for each $1$-Lipschitz observable and taking the supremum by Kantorovich--Rubinstein duality shows that $\frac1nB$ is an influence matrix in the sense of Dobrushin, if distances of laws are measured by transport (the Wasserstein distance $W_1$ for $\abs{s-s'}$). The entropy estimate uses the full exponential tilt.

Evaluate a Lipschitz extension at $rs$ while scaling the field to $ra$. The component of the displacement that can increase its squared norm also reduces the Cauchy--Schwarz bound on the tilt term.

\begin{proof}
The McShane extension \cite{McShane} given by $G(x)=\min_s\{g(s)+L\abs{x-s}\}$ extends $g$ to $\R^n$ with the same constant. (For $n=4$ such an extension is used in \cite[proof of Lemma~8]{BhBa} and by Mihajlovic \cite[proof of Lemma~8.2]{Mihajlovic}.) Convolution with a smooth probability mollifier supported in a ball of radius $\epsilon$ preserves the Lipschitz bound and incurs uniform error at most $L\epsilon$, so numerator and denominator converge. We may therefore assume that $G$ is smooth with $\abs{\nabla G}\le L$.

For $0<r\le1$ let $\langle\,\cdot\,\rangle$ be the mean on the unit sphere with density proportional to $e^{ra\cdot s+G(rs)}$. Let $v=\nabla G(rs)$, $M=\langle s\rangle$ and $m=\nu_{ra}(s)$. Both means refer to the unit direction.

\emph{The equation for the displacement.} The logarithm of the weight $e^{ra\cdot s+G(rs)}$ has the derivative $s\cdot(a+v)$ in $r$, and its gradient on the sphere is $r\bigl((a+v)-s\,s\cdot(a+v)\bigr)$. So differentiation in $r$, and an integration by parts with $-\Delta s=(n-1)s$, give
\[
 M'=\langle s\,s\cdot(a+v)\rangle-M\langle s\cdot(a+v)\rangle,\qquad
 r\,\bigl\langle(a+v)-s\,s\cdot(a+v)\bigr\rangle=(n-1)M .
\]
Eliminate the first mean, and subtract the same formula for $m$, where $v=0$. Before rescaling this gives
\[
 (M-m)'=\langle v\rangle-M\langle s\cdot v\rangle-[(n-1)/r+a\cdot m](M-m)-M[a\cdot(M-m)] .
\]
In terms of
\[
 y=\frac nr\,(M-m),\qquad q=\frac{ra}n ,
\]
the result is
\begin{equation}\label{eq:y}
 \frac rn\,y'=\langle v\rangle-M\langle s\cdot v\rangle-(1+q\cdot m)\,y-M\,(q\cdot y).
\end{equation}
Of the two terms linear in $y$, only the last can have positive scalar product with $y$.

\emph{The damping.} Set $t=\abs q$ and $K=(1+\sqrt{1+4t^2})/2$, so $K-t^2/K=1$ and $K\ge1$. We claim that
\begin{equation}\label{eq:pull}
 1+q\cdot m\ge K .
\end{equation}
For $a=0$ there is equality. Let $a\ne0$ and $x=r\abs a=nt$, let $z$ be the height in the direction of $a$, write $\E_x$ for the mean under $\nu_{ra}$, and let $p(x)=\E_xz$. Then $q\cdot m=tp$. Differentiation in $x$ gives $p'=\E_xz^2-p^2$, and an integration by parts gives $1-\E_xz^2=\frac{n-1}xp$. By symmetry $\E_xz^2$ is also the mean of $z^2$ for the weight $\cosh(xz)$. Its derivative in $x$ is the covariance of $z^2$ and $z\tanh(xz)$, and this is positive, because both increase with $\abs z$. Indeed twice the covariance is the mean product of their differences on two independent copies. Thus $\frac px=\frac{1-\E_xz^2}{n-1}$ decreases, hence $p'\le\frac px$, and therefore $1-p^2=p'+\frac{n-1}xp\le\frac{np}x=\frac pt$. This says $p\,(1+tp)\ge t$. Hence $Y=1+tp$ has $Y(Y-1)\ge t^2$, which is \eqref{eq:pull}.

\emph{The balance.} Let $U=\abs y^2$ and $\delta=y\cdot M$. Multiply \eqref{eq:y} by $y$ and combine the first two terms as $\langle v\cdot(y-\delta s)\rangle$. Since $\langle\abs{y-\delta s}^2\rangle=U-\delta^2$, this is at most $L\sqrt{U-\delta^2}$. With \eqref{eq:pull},
\[
 \frac r{2n}\,U'\le L\sqrt{U-\delta^2}+\abs\delta\,t\sqrt U-KU\le\sqrt{U(L^2+t^2U)}-KU ,
\]
by the Cauchy--Schwarz inequality for the vectors $(\sqrt{U-\delta^2},\abs\delta)$ and $(L,t\sqrt U)$. Twice the last root is at most $KU+\frac1K(L^2+t^2U)$, and $K-\frac{t^2}K=1$. What remains is
\[
 \frac rn\,U'+U\le\frac{L^2}K\le L^2,\qquad\text{hence}\qquad(r^nU)'\le n\,r^{n-1}L^2 .
\]
Both means are smooth in $r$ and vanish at $r=0$, so $M-m=O(r)$ and $U$ stays bounded as $r\to0$. Integrate from $0$ to $1$: $U(1)\le L^2$, that is, $\abs{M-m}\le L/n$ at $r=1$.
\end{proof}

\emph{Covariance and the heat bath.} Both estimates of Leake and Li used for comparison above follow from Lemma~\ref{lem:tilt} and \eqref{eq:factor}, proved below. Apply Lemma~\ref{lem:tilt} to $tg$, divide by $t>0$ and let $t\downarrow0$. Boundedness permits differentiation inside the integrals, giving $\abs{\operatorname{Cov}_{\nu_a}(s,g)}\le L/n$, hence \cite[Lemma~25]{LL} by taking scalar products. For \cite[Theorem~5]{LL}, insert $1+tG$ in \eqref{eq:factor} for bounded Lipschitz $G$. The second derivative of entropy at zero is variance, also conditionally, so for $P=N^{-1}\sum_i\mu_i$,
\[
 \langle G,(I-P)G\rangle_\mu
 =N^{-1}\sum_i\int\Var_{\mu_i}G\,d\mu
 \ge\frac{1-b/n}{N}\Var_\mu G .
\]
Each conditional expectation is an orthogonal projection, so the identity and inequality extend by density to $L^2$. For $b\ge n$ nonnegativity suffices.
\subsection*{From one spin to many: the iteration}

\begin{proof}[Proof of \eqref{eq:factor}]
We may assume $\int f\,d\mu=1$. Let $\frac bn<c<1$ and $\alpha=N-1+c$, and for probability densities $h$ of finite entropy with respect to $\mu$ put
\[
 \Phi(h)=\sum_i\Ent_\mu(\mu_ih)-\alpha\Ent_\mu(h).
\]
Since $\Ent_\mu(f)=\int\Ent_{\mu_i}(f)\,d\mu+\Ent_\mu(\mu_if)$ for each $i$, the inequality \eqref{eq:factor} with $c$ in place of $\frac bn$ says $\Phi(f)\le0$.

\emph{The step from $f$ to $f'$.} Let $A=\sum_i\log\mu_if$. For every density $h$ of finite entropy the relative entropy of $(\mu_ih)\mu$ with respect to $(\mu_if)\mu$ is not negative, which says
\[
 \Ent_\mu(\mu_ih)\ge\int\mu_ih\,\log\mu_if\,d\mu=\int h\,\log\mu_if\,d\mu ,\qquad\text{so}\qquad \Phi(h)\ge\int hA\,d\mu-\alpha\Ent_\mu(h),
\]
with equality for $h=f$. The right side is largest for the density
\[
 f'=e^{A/\alpha}\Big/\!\int e^{A/\alpha}d\mu ,
\]
since it is a constant minus $\alpha$ times the relative entropy of $h$ with respect to $f'$. Evaluating the lower bound first at its maximizer and then at $f$ gives $\Phi(f')\ge\alpha\log\int e^{A/\alpha}d\mu\ge\Phi(f)$.

\emph{Contraction of the vector of coordinate Lipschitz constants.} Let $\ell_j$ be the Lipschitz constant of $\log f$ in $s_j$, and $\ell_j'$ that of $\log f'$. Move $s_j$ by a distance $\eta$. The term $\log\mu_jf$ of $A$ does not change. In $\log\mu_if$, $i\ne j$, first change $f$ and keep the field: $f$ changes by a factor between $e^{-\ell_j\eta}$ and $e^{\ell_j\eta}$, so this costs at most $\ell_j\eta$. Then change the field $h_i$ along a segment of length at most $B_{ij}\eta$: by Lemma~\ref{lem:tilt} this costs at most $\frac{\ell_i}nB_{ij}\eta$. Hence
\[
 \alpha\,\ell_j'\le(N-1)\,\ell_j+\frac1n\sum_iB_{ij}\ell_i,\qquad\text{so}\qquad\abs{\ell'}\le\frac{N-1+b/n}{N-1+c}\,\abs\ell .
\]
The factor is less than $1$. If we repeat the step, the constants tend to $0$. Normalization places zero between the minimum and maximum of each log density. Since $\log f$ oscillates by at most $2\sum_j\ell_j$ and the mass stays $1$, the densities tend to $1$ uniformly, and $\Phi$ tends to $0$. It never decreased, so $\Phi(f)\le0$. Finally let $c$ decrease to $\frac bn$.
\end{proof}

\emph{Almost-sure displacement.} Theorem~2 of Caputo and Salez \cite{CS} asks, besides a bound on average, for couplings of the conditional laws that are close almost surely. Here this would cost more than the factor $\frac1n$. Let $\omega_0$ be the density of the height at $z=0$ for the uniform law. A small field $\epsilon$ brings the mass $\epsilon\int z_+\ds+O(\epsilon^2)=\frac{\epsilon\,\omega_0}{n-1}+O(\epsilon^2)$ into the upper half of the sphere. Here $\int z_+\ds=\omega_0\int_0^1z(1-z^2)^{(n-3)/2}dz=\omega_0/(n-1)$. If no point moves farther than $u$, this mass comes from the belt $-u\le z\le0$, which has the mass $\omega_0u+O(u^2)$. For $u\ge\epsilon$ the first-order bound is immediate. Otherwise $O(u^2)=O(\epsilon^2)$ and $u\ge\epsilon/(n-1)-C\epsilon^2$.

\subsection*{A strong outer field}
In a field much longer than $n$ a spin is held in place, and the bound $L/n$ of Lemma~\ref{lem:tilt} can be replaced by one that decays with the field.

\begin{proposition}\label{prop:field}
Let $g$ be as in Lemma~\ref{lem:tilt} and let $k=\abs a>0$. Then
\begin{equation}\label{eq:field}
 \Bigl|\frac{\nu_a(s\,e^g)}{\nu_a(e^g)}-\nu_a(s)\Bigr|\le\frac{2L}k ,
\end{equation}
and for no $n\ge2$ can the constant $2$ be replaced by a smaller one. For a pair interaction with outer fields $\abs{u_i}\ge h$, put $\Delta=\max_i\sum_j\abs{\mathsf J_{ij}}$. If $b<A$ for
\[
 A=\max\Bigl\{n,\frac{h-\Delta}2\Bigr\} ,
\]
then \eqref{eq:factor} and \eqref{eq:spins} hold with $1-\frac bA$ in place of $1-\frac bn$.
\end{proposition}

Since $b\le\Delta$, it is enough that $\Delta<n$ or $h>3\Delta$. For nearest neighbours on $\mathbb Z^m$ with coupling $\beta$ we have $\Delta\le2m\abs\beta$. We do not claim that this range of couplings is the best possible.

\begin{proof}
If $L\ge k$, the left side is at most $2\le2L/k$. Let $L<k$. As in the proof of Lemma~\ref{lem:tilt} we may assume that $G$ is a smooth extension of $g$ with the constant $L$. We use $M$, $m$ and $v$ from that proof and put $e=a/k$, $x=rk$, $m=pe$, $D=\abs{M-m}$. Here $0\le r\le1$ and $D\to0$ as $r\to0$.

Let $r>0$ and let $s^*$ be the reflection of $s$ in the hyperplane orthogonal to $e$. If $e\cdot s>0$, the exponent $ra\cdot s+G(rs)$ is larger at $s$ than at $s^*$, by at least $2r(k-L)\,e\cdot s$. Hence $M\cdot e>0$ and
\[
 D^2=\abs M^2+p^2-2p\,M\cdot e<2 .
\]
If the maximum of $D$ over $[0,1]$ is positive, take a point $r>0$ where it is attained. There $D'\ge0$. Put $w=(M-m)/D$, $y=w\cdot M$ and $\zeta=w\cdot e$, so that $D=y-p\zeta$. The formula for $(M-m)'$ in the proof of Lemma~\ref{lem:tilt} gives
\[
 0\le D'=\langle v\cdot(w-ys)\rangle-kD\Bigl(\frac{n-1}x+p+y\zeta\Bigr) .
\]
The mean is at most $L\sqrt{1-y^2}$, because $\langle\abs{w-ys}^2\rangle=1-y^2$. So it remains to show that
\begin{equation}\label{eq:bracket}
 2\Bigl(\frac{n-1}x+p+y\zeta\Bigr)\ge\sqrt{1-y^2}
\end{equation}
and that the left side is positive. From $1-p^2\le np/x$ and $n\ge2$ we get $\frac{n-1}x\ge\frac{1-p^2}{2p}$, hence $2(\frac{n-1}x+p)\ge p+\frac1p\ge2$. This proves \eqref{eq:bracket} if $y\zeta\ge0$. Otherwise $D>0$ gives $y>0>\zeta$, and $-\zeta\le1$, $-\zeta<(\sqrt2-y)/p$. The left side of \eqref{eq:bracket} is then at least
\[
 p+\frac1p-2y\min\Bigl\{1,\frac{\sqrt2-y}p\Bigr\} .
\]
If $p\ge\sqrt2-y$ this is $p+(1-\sqrt2y)^2/p\ge\sqrt2-y\ge\sqrt{1-y^2}$, where the last step follows by squaring. If $p<\sqrt2-y$ it is $p+\frac1p-2y$, which decreases in $p\le1$ and so is at least its value at $\min\{1,\sqrt2-y\}$. At $1$, where $y\le\sqrt2-1$, this value is $2-2y>1$. At $\sqrt2-y$ the previous case applies. In all cases the bound is positive. Hence $kD\le2L$ at the maximum, and in particular at $r=1$.

The constant is the best possible: take $g(s)=-(k+\sqrt k)\,e\cdot s$. Then $L=k+\sqrt k$, and the tilted law has the field $-\sqrt k\,e$. With $p(x)=\int z\,d\nu_{xe}$ the displacement is $p(k)+p(\sqrt k)$, and $\frac kL\bigl(p(k)+p(\sqrt k)\bigr)\to2$ as $k\to\infty$.

For the interaction, all fields that can act on $s_i$ lie in the ball of radius $\Delta$ about $u_i$. The ball is convex, so if $h>\Delta$ every segment between two of them stays at distance at least $h-\Delta$ from $0$. By Lemma~\ref{lem:tilt} and \eqref{eq:field} the function $a\mapsto\log\nu_a(e^g)$ has the Lipschitz constant $L/A$ on this ball. In the proof of \eqref{eq:factor} replace $n$ by $A$ in the contraction step and take $\frac bA<c<1$. Nothing else changes, and \eqref{eq:spins} follows from \eqref{eq:factor} as before.
\end{proof}

\subsection*{The constant cannot be improved}
Let $0<b<n$, and let all couplings be equal, $\mathsf J_{ij}=\frac b{N-1}$ for $i\ne j$, without fields. Then $\norm{\abs{\mathsf J}}=b$. Put $X=N^{-1/2}\sum_is_i$, and let $\E_0$ be the mean for independent uniform spins. With respect to this law $\mu$ has a density proportional to $\exp\bigl(\frac{bN}{2(N-1)}\abs X^2\bigr)$. For independent spins $X$ tends in law to a Gaussian vector with covariance $\frac1n\mathrm{Id}$, and $\E_0e^{v\cdot X}\le e^{\abs v^2/2n}$ since $\E_0e^{v\cdot X}=Z(\abs v/\sqrt N)^N$ and $\log Z(k)\le k^2/(2n)$ by integration of \eqref{eq:mean}. Write $e^{h\abs X^2/2}$ as the mean of $e^{\sqrt h\,\Gamma\cdot X}$ over a standard Gaussian vector $\Gamma$. This gives $\E_0e^{h\abs X^2/2}\le(1-\frac hn)^{-n/2}$ for $0\le h<n$.

Choose $b<h_1<h_2<n$. For large $N$ we have $\frac{bN}{N-1}<h_1$, and the bound for $h_2$ makes the tails of $\abs X^2e^{h_1\abs X^2/2}$ uniformly small. For $\abs X>R$ the bound is $\sup_{u>R}u^2e^{-(h_2-h_1)u^2/2}(1-h_2/n)^{-n/2}$. We can pass to the limit in the second moment and in the normalising constant. The limit law has a density proportional to $e^{-n\abs x^2/2+b\abs x^2/2}$, hence $\Var_\mu(X_1)\to\frac1{n-b}$.

Each marginal is uniform by simultaneous orthogonal invariance, and $|\nabla_iX_1|^2=(1-s_{i1}^2)/N$, so $\int\sum_i\abs{\nabla_iX_1}^2d\mu=\frac{n-1}n$ for every $N$. If \eqref{eq:spins} holds with a constant $\rho$ for every $N$, insert $F=1+\epsilon X_1$ and let $\epsilon\to0$: this gives $\rho\Var_\mu(X_1)\le\frac{n-1}n$. Now let $N\to\infty$. Hence $\rho\le\frac{n-1}n(n-b)=(n-1)(1-\frac bn)$. For $b=0$ take one spin.

For every $b$ we have $\Var_\mu(X_1)=\frac1n\int\abs X^2d\mu$, whose derivative in $b$ is $\frac N{2n(N-1)}\Var_\mu(\abs X^2)\ge0$. Thus for $b\ge n$ and every fixed $0<b'<n$ the limit inferior of the variance for $N\to\infty$ is at least $\frac1{n-b'}$. Let $b'\uparrow n$. The variance diverges, ruling out a positive bound uniform in $N$.

\subsection*{Where linearity is used}
Both \eqref{eq:factor} and \eqref{eq:spins} can fail if one adds on-site quadratic terms while measuring only the intersite interaction. Take two spins on the circle, at angles $\theta_1$ and $\theta_2$, with $H=\frac32\cos\theta_1\cos\theta_2+k(\cos2\theta_1+\cos2\theta_2)$. Here the bilinear part has the norm $b=\frac32$, and $1-\frac b2=\frac14$. Put $f=1+\epsilon(\cos\theta_1+\cos\theta_2)$ in \eqref{eq:factor} and let $\epsilon\to0$. Then the quotient of the right side and $\Ent_\mu(f)$ tends to the sum of the two mean conditional variances of $\cos\theta_1+\cos\theta_2$, divided by its variance. As $k\to\infty$ the cosines become signs with correlation $t=\tanh\frac32$, and this quotient tends to $\frac{2(1-t^2)}{2+2t}=1-t<\frac1{10}$, which is less than $\frac14$. The one-site base law proportional to $e^{k\cos2\theta}$ concentrates equally at $0,\pi$ by symmetry and exponential suppression elsewhere. The tilts $e^{3c\cos\theta/2}$ for $|c|\le1$ are uniformly bounded, equicontinuous and bounded below by a positive constant, so normalized moments converge uniformly. Linearization of the diffusion inequality would give a positive uniform Poincar\'e constant, impossible since $\Var_\mu(\cos\theta_1)\to1$ and $\E_\mu\sin^2\theta_1\to0$.

\subsection*{The signs of the couplings}
For scalar pair couplings $b$ ignores signs. We can split an interaction into a part that is controlled by $b$ and a pair part that is controlled by the width of its spectrum.

\begin{proposition}\label{prop:signs}
Let $H=H_0+\frac12\sum_{i\ne j}S_{ij}\,s_i\cdot s_j$, where $H_0$ is linear in each spin, with norm $b$, and $S$ is a real symmetric matrix whose largest and smallest eigenvalues differ by $\omega$. If $b+\omega<n$, the inequality \eqref{eq:spins} holds with the constant $(n-1)\bigl(1-\frac{b+\omega}n\bigr)$.
\end{proposition}
For $H_0=0$, taking the limit of positive definite shifts, this is Eriksson's second criterion \cite[Theorem~1.2(ii)]{Eriksson}, with $n-1$ for one spin.
\begin{proof}
As Bauerschmidt and Bodineau do \cite{BB}, we write the pair part as a mean over a Gaussian field. Then we adapt Eriksson's estimate of the entropy \cite[proof of Theorem~1.2(ii), pp.~17--18]{Eriksson} to the remaining interaction $H_0$.

\emph{The mixture.} Shift $S$ to have minimum eigenvalue zero. Restoring its diagonal adds only $\operatorname{tr}(S)/2$ to the pair energy. Put $T=S^{1/2}\otimes I_n$, so $\norm T^2=\omega$. For $\zeta\in(\R^n)^N$ let $P_\zeta$ have density $e^{H_0+T\zeta\cdot s}/Z_0(\zeta)$. Since $e^{\abs{Ts}^2/2}$ is the Gaussian mean of $e^{\zeta\cdot Ts}$, $\mu$ is the mixture $\int P_\zeta\,d\pi(\zeta)$, where $\pi$ has density proportional to $Z_0(\zeta)\,e^{-\abs\zeta^2/2}$. The norm $b$ does not see the field $T\zeta$, so \eqref{eq:factor} and Theorem~\ref{thm:spins} hold for every $P_\zeta$.

\emph{The covariance in every field.} Let $a=n-b$. For $Y=\sum_iv_i\cdot s_i$ take $f=1+\epsilon Y$ in \eqref{eq:factor} and let $\epsilon\to0$: $(1-\frac bn)\Var Y$ is at most the sum of the mean conditional variances of $v_i\cdot s_i$. Differentiate the tilt in Lemma~\ref{lem:tilt} at zero for $g=\epsilon v_i\cdot s_i$ and take the scalar product with $v_i$. The resulting sum is at most $\frac1n\abs v^2$. Consequently the covariance of $s$ is at most $\frac1a\mathrm{Id}$, under $P_\zeta$ and in any other field.

First, for $\pi$. We have $\nabla^2\log Z_0=T\operatorname{Cov}_{P_\zeta}(s)\,T\preceq(\omega/a)I$. The Hessian of $\frac12\abs\zeta^2-\log Z_0$ is bounded below by $(1-\omega/a)I$, and by the criterion of Bakry and \'Emery this is a logarithmic Sobolev constant of $\pi$.

Second, for a change of the mean. The second derivative of $\tau\mapsto\log P_\zeta(e^{\tau Y})$ is the variance of $Y$ in a shifted field, hence at most $\frac1a\abs v^2$, and so $\log P_\zeta(e^{Y-P_\zeta Y})\le\frac{\abs v^2}{2a}$. Let $q$ be a density with respect to $P_\zeta$, and $\delta=P_\zeta(qs)-P_\zeta(s)$. Nonnegativity of relative entropy against the normalized tilt $e^Y/P_\zeta(e^Y)$ gives $v\cdot\delta\le\Ent_{P_\zeta}(q)+\frac{\abs v^2}{2a}$ for every $v$, and with $v=a\delta$ we get $\abs\delta^2\le\frac2a\Ent_{P_\zeta}(q)$.

\emph{The two entropies.} Replacing $F$ by $\sqrt{F^2+\epsilon}$, which does not increase the energy, we may assume $F>0$. At the end let $\epsilon\downarrow0$ by continuity of entropy for bounded functions. Let $G(\zeta)^2=P_\zeta(F^2)$ and $e(\zeta)=\Ent_{P_\zeta}(F^2)$. Then $\nabla G^2=G^2\,T\delta$, with $\delta$ as above for $q=F^2/G^2$. Hence $\abs{\nabla G}^2=\frac14G^2\abs{T\delta}^2\le\frac{\omega e}{2a}$, and
\[
 \Ent_\mu(F^2)=\int e\,d\pi+\Ent_\pi(G^2)\le\Bigl(1+\frac{\omega}{a-\omega}\Bigr)\int e\,d\pi\le\frac a{a-\omega}\cdot\frac{2n}{(n-1)\,a}\int\sum_i\abs{\nabla_iF}^2d\mu,
\]
by the inequality for $\pi$ and by Theorem~\ref{thm:spins} for $P_\zeta$. Since $\frac{n}{(n-1)(a-\omega)}$ is the inverse of $(n-1)\bigl(1-\frac{b+\omega}n\bigr)$, this is the claim.
\end{proof}

\emph{A cycle with a signed perturbation.}
On a cycle of $N=4^m\ge256$ sites, a signed perturbation can give $b+\omega=13n/16$ in Proposition~\ref{prop:signs} even though the full interaction fails the absolute norm test and both spectral criteria.
Appendix~\ref{app:examples} gives the construction and checks the thresholds.

\subsection*{Examples}
The table gives lower bounds for the logarithmic Sobolev constant, the same for every size of the system. In the first two lines all outer fields are allowed. For the last line start without fields, and fix the links of a forest of straight lines, described in the proof, to $1$ by a gauge transformation. After that, every linear field on the remaining links is allowed. The last bound concerns only the product metric on the remaining variables. The second row applies to the original link diffusion.
\begin{center}\medskip\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lllc@{}}
\hline
system & bound for $b$ & constant at least & positive for\\
\hline
pairs ($O(n)$ model; $n=3$: Heisenberg), $\abs{\mathsf J_{ij}}\le\beta$, degree $\le\Delta$ & $\beta\Delta$ & $(n-1)\bigl(1-\frac{\beta\Delta}n\bigr)$ & $\beta\Delta<n$\\
$\mathrm{SU}(2)$ gauge theory on a box in $\mathbb Z^4$ & $18\beta$ & $3\bigl(1-\frac92\beta\bigr)$ & $\beta<\frac29$\\
\quad remaining links, straight-line forest fixed to $1$ & $12\beta$ & $3(1-3\beta)$ & $\beta<\frac13$\\
\hline
\end{tabular}\medskip
\end{center}
\noindent For the gauge theory the weight without fields is $\exp\bigl(\beta\sum_p\frac12\operatorname{Re}\operatorname{Tr}U_p\bigr)$, with $\beta\ge0$, where $U_p$ is the product of the link variables around the plaquette $p$, inverted on links that are passed backwards. ($\beta=4/g^2$ for the usual gauge coupling $g$.) Each plaquette $p$ is counted once, the box has free boundary, and each link has the metric of $\mathbb S^3$. With $\operatorname{Re}\operatorname{Tr}$ in place of $\frac12\operatorname{Re}\operatorname{Tr}$ the ranges are halved.

Appendix~\ref{app:examples} proves the table bounds by counting the partners of each link before and after fixing the forest.

\subsection*{Gauge fields, uniqueness and clustering}
The following comparisons use the coupling convention of the table. For a Wilson exponent $N\beta'\sum_p\operatorname{Re}\operatorname{Tr}U_p$ our $\mathrm{SU}(2)$ coupling is $\beta=4\beta'$. Bhattacharjee and Bhattacharya \cite[Theorem~E]{BhBa} state uniqueness of the infinite-volume measure and exponential clustering of local Lipschitz observables for $\beta<\frac29$, by Dobrushin's method with the transport distance. For gauge-invariant local observables in the forest gauge they state convergence along free boxes and, for Lipschitz observables, exponential decay of correlations for $\beta<\frac13$, and with a computer-assisted estimate for blocks of links for $\beta\le0.345$ \cite[Theorems~1 and~3]{BhBb}. Mihajlovic \cite[Theorems~9.1 and~10.10]{Mihajlovic} also treats $\beta<\frac29$, and states uniqueness for $\beta<\frac13$ with exponential clustering for gauge-invariant local Lipschitz observables. The finite-box logarithmic Sobolev bounds in the table depend only on the forest construction and the spin inequality.

For the logarithmic Sobolev inequality in dimension four, Shen, Zhu and Zhu \cite[Theorem~1.4]{SZZ} have the range $\beta<\frac1{12}$, for the infinite-volume measure. Eriksson has $\beta<\frac19$ without gauge fixing \cite[Theorem~1.3(a)]{ErikssonC}, and $\beta\le0.1752$ in an axial gauge on free boxes \cite[Theorem~1.4(b) and Table~2]{ErikssonB}. For gauge-invariant functions he has since extended the range without gauge fixing \cite{ErikssonE}. Demin \cite[Theorem~1.5(ii), Proposition~6.4 and Remark~6.5]{DeminB} has $\beta\le0.155274$, with a version for compact products of the criterion of Otto and Reznikoff \cite[Theorem~1]{OR} (see also Marton \cite[Section~2, Theorem~2]{Marton} for Euclidean spaces). With the single-link constant $3$ from Theorem~\ref{thm:main}, the same row-sum criterion gives $3-18\beta>0$, or $\beta<\frac16$. In dimension two, Piazza and Shen \cite[Theorem~1.1]{PS} prove the inequality for $\mathrm{SU}(N)$, $N\ge2$, on tori at \emph{every} real coupling, uniformly in the volume.

\section*{Tools}
The author supplied the initial ideas and a first draft, and directed the work. The proofs and calculations were developed and checked with OpenAI Codex (GPT-6.3-Astra) and Claude Code (Claude Opus 5.5), which were also used to revise the text. The author understands the overall structure and strategy of the proofs and has checked most of the detailed arguments, though the manuscript has not yet been reviewed by an external expert in the field. The author takes responsibility for the content.

Lean~4.27.0 with Mathlib verifies Theorem~\ref{thm:main} for real $H^1$ functions with weak tangential gradient, including sharpness and equality. On the round sphere it verifies attainment and axiality under either criterion of Section~\ref{sec:wider} and the concave consequence. It verifies Theorem~\ref{thm:stable}, including optimality of the power, and Lemma~\ref{lem:gap} in the form of a Poincar\'e bound strictly above $d$. The explicit gap bound and the constants of Propositions~\ref{prop:sharp} and~\ref{prop:explicit} are proved by hand.

For Section~\ref{sec:two} it verifies the one-axis bound $\mathcal D(h)\ge S_d(\int(e\cdot\xi)^2h\ds)$ and that the constant $1$ in the Moment Theorem cannot be improved. For Section~\ref{sec:use} Lean verifies the optimal rate $2d$ in the entropy dissipation inequality, the instantaneous flocking estimate in normalised entropy form, the inequality for $1\le q<2$ and existence of a smooth counterexample for $q>2$ in positive field. The passage to the diffusion in time and the quantitative excess are by hand. For Section~\ref{sec:spins} Lean verifies Lemma~\ref{lem:tilt} with the sharpness of its constant, the entropy factorization \eqref{eq:factor}, Theorem~\ref{thm:spins} with its optimality over all sizes, Propositions~\ref{prop:field} and~\ref{prop:signs}, and the bound for the gauge examples from the length of a face and the number of faces at a link. The rest of the Moment Theorem and the other corollaries and examples are proved by hand. The recorded axiom checks use only the three standard axioms of Lean.

The Lean source is at \url{https://github.com/PugTy/log-sobolev-sphere-linear-field}, release v1.0.

\clearpage
\appendix
\section{Existence and positivity}\label{app:basic}
\begin{proof}[Proof of the first part of Lemma~\ref{lem:basic}]
For the potential $\kappa^2z^2$, Demin \cite[Lemma~3.1]{DeminB} proved all this except \eqref{eq:stab}. We give the proof for a smooth potential, which Section~\ref{sec:two} needs.

\emph{Existence.} Let $q>2$ be below the critical exponent of Sobolev. By Jensen's inequality for the measure $g^2\sigma$, $\int g^2\log g^2\ds\le\frac2{q-2}\log\int\abs g^q\ds$, and by Sobolev's inequality this is at most $C\log\bigl(C+C\int\abs{\nabla g}^2\ds\bigr)$. A minimising sequence is therefore bounded in $H^1$. Compact embedding gives a strongly convergent subsequence in $L^q$, and sub-$q$ growth gives uniform integrability of $g_j^2\log g_j^2$, hence convergence of entropies. Since the energy is lower semicontinuous, the limit is a minimiser.

\emph{The equation.} As $\J(\abs g)=\J(g)$, we may vary $g$ among all real functions, and \eqref{eq:EL} holds weakly. Testing it with $g$ gives $4c=\min\J$. Now fix $0<\epsilon<\frac1d$, so that $\abs{s\log s}\le C(1+s^{1+\epsilon})$ for $s\ge0$. If $g\in L^r$, $r\ge2$, elliptic regularity gives $W^{2,p}$ for $p=r/(1+\epsilon)$. For $2p>d$ this gives boundedness, for $2p=d$ every finite integrability exponent, and otherwise $1/r_{\rm new}=(1+\epsilon)/r-2/d\le1/r-1/d$. After finitely many steps $g$ is bounded, so $g\in W^{2,p}$ for all finite $p$. Hence $g$ and $g\log g$ are H\"older continuous, and $g\in C^2$.

\emph{Positivity.} The term $\log g$ is singular at a zero. Suppose that $g$ has a zero, and let $v(r)$ be the mean of $g$ over the geodesic sphere of small radius $r$ about it. Near the zero, \eqref{eq:EL} gives $\Delta g\le C\beta(g)$, where $\beta(s)=s(1-\log s)$ is increasing and concave on $[0,1]$. For $d=1$ the mean is over the two points at distance $r$. In higher dimensions the angular Laplacian averages to zero in polar coordinates. Since $\beta$ is concave, $v''+(d-1)\cot r\,v'\le C\beta(v)$, with $v(0)=v'(0)=0$. On an interval on which $v'>0$, and at whose left end $v'=0$, multiply by $v'$, drop the term with $\cot r>0$, and integrate. This gives $(v')_+^2\le2C\int_0^v\beta\le C'v^2(1+\abs{\log v})$ everywhere. To rise from a level $\delta$ to a level $a>\delta$, $v$ therefore needs at least the distance $C'^{-1/2}\int_\delta^adv/\bigl(v\sqrt{1+\abs{\log v}}\bigr)$, which tends to infinity as $\delta\to0$. Hence $v$ cannot leave the value $0$, and $g=0$ near the zero. The set of zeros is open and closed, hence $g=0$, which is impossible. Since $g$ is positive, $g\log g$ is as smooth as $g$, and \eqref{eq:EL} gives that $g$ is smooth.
\end{proof}

\section{Spherical suspensions}\label{app:susp}
\begin{proof}[Proof of the suspension assertion in Section~\ref{sec:wider}]
For the round link and nonnegative slices compare Demin \cite[Proposition~2.2]{DeminB}. Sort each slice about the same pole. The slice laws survive and $L^2$ distances contract. After a common shift to nonnegative values the product integral is the double integral of intersection masses of superlevel sets, maximised by nested caps. Thus the curve of sorted slices is Lipschitz in $L^2$ on compact strips. By the Hilbert space differentiation theorem its derivative is the weak radial derivative and has norm at most that of the original derivative almost everywhere, by difference quotients. Together with the angular hypothesis this bounds the round energy. Bounded sorted functions extend across the tips in $H^1$ by cutoffs on $[\epsilon^2,\epsilon]$ linear in log distance, costing at most $O(1/|\log\epsilon|)$ since the squared derivative integrates against $O(r^{d-1})\,dr$.
Contraction and weak lower semicontinuity extend the comparison to the closure, preserving slice laws by $L^2$ convergence on almost every slice along a subsequence. The entropy is therefore the same as on the round sphere and is finite by Sobolev embedding. Smooth height minimisers lift unchanged. Conversely every minimiser sorts to a round minimiser, so almost every signed slice law is a point mass.
\end{proof}

\section{An explicit stability constant}\label{app:constant}
\begin{proposition}\label{prop:explicit}
In Theorem~\ref{thm:stable}, write $k=\kappa$, $n=d+1$ and $\epsilon_0=e^{-5000}$. One may take
\[
 c=\begin{cases}
 10^{-5}k^2/n& k\le\epsilon_0\sqrt n,\\
 e^{-6000}d& k\ge e^{20000n},\\
 c_{\rm mid}&\text{otherwise}.
 \end{cases}
\]
The series below for $c_{\rm mid}$ has absolute truncation error at most $2^{1-M}$ through term $M\ge2$.
\end{proposition}
\begin{proof}
Use $W,N,\delta,g,K,e_a,D_a$ as in Section~\ref{sec:stable}, with $m=(\log Z)'$. The first two estimates apply in all three ranges. We use them first to separate the two lines at small $k$, then to control the mass near each pole at large $k$. For intermediate fields we approximate the deficit away from the lines by finite lists. Their size can make the series expensive to evaluate.

\emph{An entropy estimate near a line.}
Under $e_a^2\sigma$ write $g/e_a=m+w$, with mean $m$, $\int w^2=s^2=1-m^2$. For $0<\eta\le1/10$ clip $w$ to $[-h,h]$, $h=\eta/10$, calling the result $b$ and putting $v=w-b$. Write $E$ for energy under this probability. If $s\le e^{-30/\eta}$, then
\[
 D_a(g)\ge4E(b)-(4+4\eta)d\int b^2+100d\int v^2 .
\]
Indeed for $F(x)=x^2\log x^2$, $F''=6+4\log|x|$ is locally integrable and Taylor's integral formula holds across zero. The remainder at $m$ is at most $(3+2\log(1+|w|))w^2$. An upper bound is
$(3+\eta)b^2+(20/\eta)v^2+v^2\log(1+v^2)$. To see this, use $\log(1+|w|)\le h+\log(1+|v|)$, $2\log(1+|v|)\le\log2+\log(1+v^2)$ on the last square, and bound the mixed terms by $7|bv|+4hv^2$ (including $2b^2|v|$).
For $M=\int v^2>0$, Jensen under $v^2/M$ gives
$\int v^2\log(1+v^2)\le\Ent(v^2)+M\log(M+s^2/h^2)$ since $v$ is supported on mass at most $s^2/h^2$. The logarithm is at most $-20/\eta-50$. Use $F(m)\le-s^2+s^4$, $s^2\ge\int(b^2+v^2)$, energy splitting and Theorem~\ref{thm:main} on $v$. The case $M=0$ needs no Jensen step.

In particular for $a=\pm K$ take $\eta=\delta/[100(d+\delta)]$ and $r=e^{-30/\eta}$. Since $(\int b)^2=(\int v)^2\le s^2\int v^2/h^2$, the gap used at strength $d+\min(d,\delta)$ gives, for $s\le r$,
$D_K(g)\ge\min(\delta,d)s^2$ by $s^2\le2\int(b^2+v^2)$. When $\delta\ge10d$ we may instead use $\eta=1/50$, $r=e^{-1500}$ and just the gap $11d$.

\emph{A uniform energy estimate.}
For unit $g$ put $X=\int|\nabla g|^2\ds$ and $B=d(d+2)$. Then
\[
 \Ent_\sigma(g^2)\le 2(d+2)\log(1+X/B),\qquad D_0(g)\ge 2X^2/(B+X).
\]
\label{tracecalc}Here are details of the heat flow computation (cf.\ \cite{DEL,BDS}). For smooth positive $u$ on the sphere of dimension $D$ write $A=\int(\Delta u)^2-D\int|\nabla u|^2$, $Q=\int|\nabla u|^4/u^2$, $C=\int\Delta u\,|\nabla u|^2/u$. Integration by parts gives $C=Q-2\int\nabla^2u(\nabla u,\nabla u)/u$. The squared norm integral of the traceless Hessian is $(D-1)A/D$ by integrated Bochner, and that of the traceless part of $\nabla u\otimes\nabla u/u$ is $(D-1)Q/D$. Removing the trace gives
\[
 (D+2)C\ge DQ-2(D-1)\sqrt{AQ}.
\]
For $D=d$, evolve $u^2$ by heat. Then $u_t=\Delta u+|\nabla u|^2/u$, so $X'=-2(dX+A+C)\le-2dX-2X^2/(d+2)$ by completing the square and $Q\ge X^2$. Thus the time derivative of $2(d+2)\log(1+X/B)$ is at most $-4X$, the entropy derivative. Both quantities tend to zero. Approximate $|g|$ by smooth positive unit functions in $H^1$ and use lower semicontinuity of entropy. Integrating $t/(1+t)$ from zero to $X/B$ gives the second bound.

\emph{Weak fields and large dimension.}
Suppose $k\le\epsilon_0\sqrt n$. Put $u=k^2/n$. Assume for contradiction $D_K(g)<10^{-5}uR^2$. By projection onto constants and the triangle inequality, $R^2\le2X/d+u$ (use $\|1-e_K\|_2^2\le u/2$ as below). By \eqref{eq:mean} (also obtained directly by integrating $(k^dm)'=k^d(1-m^2)$ as in Section~\ref{sec:stable}),
$k^2d/n-2d\log Z(k)\le k^4/n^2$.
The Moment Theorem uses only Theorem~\ref{thm:main}, Sections~\ref{sec:functional}--\ref{sec:one} and the trace calculation here. By \eqref{eq:two} and $\|z^2-1/n\|_2\le2/n$,
$D_0\le D_K+u^2+2u\sqrt{D_0}$. The uniform energy estimate implies $X\le D_0+n\sqrt{D_0}$. Substitution gives $\sqrt{D_0}\le3u$, hence $X\le 5k^2$. Orient $g$ to have positive mean. By uniform Poincar\'e, $\|g-1\|_2\le5k/\sqrt n$.

Choose $a$ so that $g$ and $e_a$ have proportional projections onto constants and first harmonics. Indeed the ratio of vector moment to mean for $e_a$ is $m(|a|/2)a/|a|$ (zero at zero), where $m=(\log Z)'$. For $g$ its length is at most $6k/n$ by Cauchy--Schwarz in the moment direction. By \eqref{eq:mean} and continuity we can take $|a|\le16k$. Since $\|e_a-1\|_2^2\le 2(1-1/\sqrt{Z(|a|)})\le |a|^2/(2n)$, the distance $s$ to its line is at most $20k/\sqrt n$. Now write $g=m_0e_a+w e_a$ as in the clipping estimate. With $P$ the uniform projection through degree one, $P(we_a)$ is parallel to $Pe_a$ and $we_a\perp e_a$. Thus $\|P(we_a)\|_2\le 30\epsilon_0 s$ by taking the scalar product with $e_a$.

Use $\eta=1/50$. With norms of $b,v$ under $e_a^2\sigma$, we obtain
\[
 E(b)\ge 1.98n\|b\|^2-3n\|v\|^2,\qquad D_a(g)\ge3.5(d+2)s^2 .
\]
Indeed for $U=be_a$, $Y=\int|\nabla U|^2\ds$, the degree-two gap gives $Y\ge2n(\|b\|^2-(30\epsilon_0s+\|v\|)^2)$. For height $x$ along $a$, integrating $\operatorname{div}(x\nabla x)$ gives $n\|xU\|_2^2\le\|U\|_2^2+2\|xU\|_2\sqrt Y$. Hence $\|xU\|_2\le\|U\|_2/\sqrt n+2\sqrt Y/n$. Conjugation gives $E(b)\ge Y-d|a|\|xU\|_2\|U\|_2/2\ge.999Y-.001n\|b\|^2$.
For this $\eta$ the Jensen logarithm above is at most $-2900$, so the coefficient $100d$ may be replaced by $3000d$. Now use $s^2\le1.01\|b\|^2+101\|v\|^2$.

\emph{Cost of changing the field.}
Let $T=aa^{\mathsf T}-KK^{\mathsf T}$, $L=\|T\|_{\rm F}$ (Frobenius norm), $t=|a|^2$, $j=k^2$, $p(t)=m(\sqrt t)/\sqrt t$ extended at zero, and let $\theta$ be the angle between the fields, arbitrary if $a=0$. Then
\[
 D_K(e_a)=d\int_t^j(p(t)-p(y))\,dy+j(1-np(t))\sin^2\theta
 \ \ge\ \frac{.99d L^2}{2n^2(n+2)} .
\]
Indeed the axial and transverse moments are $1-dp(t)$ and $p(t)$ by parts. Also $p(t)=1/n-\int_0^1 x^d m(x\sqrt t)^2\,dx$. In this range \eqref{eq:mean} gives $m(y)/y\ge.999/n$, and $m'(y)=1-dm(y)/y-m(y)^2\ge.999/n$ for $0\le y\le16k$. Thus $-p'\ge.99/[n^2(n+2)]$. Use $L^2=(t-j)^2+2tj\sin^2\theta$.

By \eqref{eq:J} the error in replacing $D_K(g)-D_a(g)$ by $D_K(e_a)$ is $\int q(g^2-e_a^2)\ds$, $q=\xi^{\mathsf T}T\xi-\operatorname{tr}(T)/n$. Its modulus is bounded by
$2.01\sqrt{2/[n(n+2)]}\,Ls+4Ls^2$.
Indeed $\|q\|_\infty\le2L$, $\|q\|_2^2\le2L^2/[n(n+2)]$ by fourth moments, and
$\|qe_a\|_2^2\le\|q\|_2^2+\|q\|_4^2\sqrt{Z(2|a|)/Z(|a|)^2-1}$.
Here $\|q\|_4\le30L/n$ by diagonalizing $T$ (rank at most two), $\int x^8\ds=105/[n(n+2)(n+4)(n+6)]$ and $\log Z(y)\le y^2/(2n)$. Expand $g^2$ about $m_0e_a$ to finish the estimate.
Since $L\le257k^2$, absorbing the mixed term into $3.2(d+2)s^2$ gives
\[
 D_K(g)\ge .2(d+2)s^2+.03dL^2/[n^2(n+2)] .
\]
Indeed $2.01^2 n/[6.4d(d+2)]\le.421$. Keep the fitted $a$ fixed and choose $K'\in\{K,-K\}$ with $a\cdot K'\ge0$. If $|a|\ge k/2$, expanding $|a-K'|^2=(|a|-k)^2+2|a|k(1-|\cos\theta|)$ gives $j|a-K'|^2\le2L^2$. Otherwise $|a-K'|\le3k/2$ and $L\ge3j/4$, so $j|a-K'|^2\le4L^2$. Along the segment from $a$ to $K'$ the derivative of $e_a$ in a unit direction has squared norm one quarter of the corresponding variance, at most $1/(2n)$ by Cauchy--Schwarz, fourth moments and the same exponential bound. Thus $R\le\|g-m_0e_{K'}\|_2\le s+|a-K'|/\sqrt{2n}$, and in particular $R^2\le2s^2+8L^2/(nj)$. This contradicts the assumed deficit.

\emph{Strong fields.}
Suppose $k\ge e^{20000n}$ and $D_K(g)<e^{-6000}d$. Split $g$ into $g_i=\chi_i g$, $i=+,-$, with $\chi_+=\sin\phi$, $\chi_-=\cos\phi$ and $\phi$ equal to $\pi(z+1/2)/2$ clipped to $[0,\pi/2]$. Write $p_i=\|g_i\|_2^2$, $G_i=g_i/\sqrt{p_i}$ when $p_i>0$, $H(p)=-\sum p_i\log p_i$ and $P=\int_{|z|\le1/2}g^2\ds$. Expanding both energy and entropy gives
\[
 \sum p_iD_K(G_i)+2dH(p)\le D_K(g)+(10+2d\log2)P .
\]
Indeed the added energy is $4\int g^2|\nabla\phi|^2\ds$ and the pointwise binary entropy of the partition is supported on the belt. Since $D_0\ge0$, $k^2\int Wg^2\ds\le D_K(g)+2dk$, so $P\le4d/k$. Consequently the smaller mass is at most $H(p)\le e^{-5900}$ and the larger piece $G$ has deficit at most $d$. Orient it to be supported on $z\ge-1/2$ by reflection.

Put $E=\int|\nabla(G/e_K)|^2e_K^2\ds$. As before $k^2\int WG^2\ds\le d+2dk$, and $D_0(G)\le d+2dk$, so its uniform energy is at most $4dk$ by the uniform energy estimate. Thus
\[
 4E=D_K(G)+2d\left(\Ent_\sigma(G^2)+\log Z(k)-k\int zG^2\ds\right)
 \le 100n^2\log k .
\]
Use $1-z\le2W$ on the support and the logarithmic energy bound. Now $\delta\ge k/(10N)$, $N=d+2$, so the distance of $G$ to the constant line in tilted variables is at most $\sqrt{250Nn^2\log k/k}$. Returning to $g$ costs at most twice the square root of the smaller mass since $(1-\chi_i)^2\le1-\chi_i^2$. Thus $R\le e^{-1500}$ and the local estimate applies.

\emph{A series for the intervening fields.}
Use $r,\delta$ from the local estimate, $A=10(n+k)^2$. If $D_K(g)\le1$ then $D_0\le1+2dk$, hence $X\le A$. We give the details to make the constant evaluable using only finite sums, integrals of specified functions and a geometric tail.

Take $q=2+1/d$, $S=10(2d+1)^d$. For uniform norms $\|u\|_q\le S\sqrt{\|u\|_2^2+E_\sigma(u)}$. Indeed group degrees $0,1$ together and $2^i$ through $2^{i+1}-1$ for $i\ge1$. The evaluation norm on each block is the square root of its dimension by rotations and integration, at most $2(2d+1)^{d/2}2^{id/2}$ by counting polynomial restrictions through degree $2^{i+1}-1$ (reduce the last coordinate to power at most one). Interpolate with $L^2$ and sum by Cauchy--Schwarz with weights $2^i$, since $d(1/2-1/q)<1/4$. For unit functions of energy at most $2A$ this implies
\[
 |\Ent_\sigma(g^2)-\Ent_\sigma(u^2)|\le C\|g-u\|_2,\qquad
 C=100d(1+S\sqrt{1+2A})^2 .
\]
Indeed $|F'(x)|\le 20d(1+|x|^{q/2})$ and the segment has the same norm bounds.

For integer $m\ge2$ choose a fixed real orthonormal harmonic basis through degree $m$ (e.g.\ Gram--Schmidt in degree then lexicographic order on monomials, skipping dependencies), of size $J$. Form the finite list $\mathcal U_m$ by normalizing every nonzero vector with coefficients in $[-1,1]$ that are multiples of $1/(Jm^4)$. Put $h_m=\sqrt A/m+m^{-4}$. For $h_m\le1/4$ every unit $g$ of energy $X\le A$ has a list member $u$ within $2h_m$ with energy at most $X+b_m$, where
$b_m=A/(1-h_m)^2-A$.
Indeed truncate (the discarded squared mass is at most $A/m^2$), round towards zero and normalize. Rounding only lowers energy before normalization.
Define $a_m=0$ if $h_m>1/4$ or $b_m>A$, and otherwise put
\[
 \begin{aligned}
 a_m&=\left[\min_{u\in\mathcal U_m}
 \{D_K(u)+(r-R(u))_+\}-4b_m-2h_m(2dC+2k^2+1)\right]_0^1,\\
 c_{\rm mid}&=\min(1,\delta,d)\sum_{m=2}^\infty 2^{1-m}a_m ,
 \end{aligned}
\]
where brackets clip to $[0,1]$ and $R(u)$ here denotes distance in uniform variables. Thus truncating at $M$ costs at most $2^{1-M}$. For $R(g)\ge r$ the approximation, the entropy modulus and the Lipschitz bound one for distance give $a_m\le D_K(g)$, also if $D_K(g)>1$. For $R(g)<r$ use the local estimate.

Here is a termination proof using only finitely many low coordinates and a curvature estimate. Extend $D_K$ homogeneously of degree two, using $\Ent_\sigma$ in the uniform expression. Put $C_*=12d+8B+2k^2$. Along the segment between two list members $u,v$, with $w=u-v$, its second derivative is at least $4E_\sigma(w)-C_*\|w\|_2^2$. Indeed take $\|w\|_2=1$ for the directional derivative at a nonzero polynomial $p$. Differentiating the mass correction gives the entropy second derivative at most $6+2\int w^2\log(p^2/\|p\|_2^2)\ds\le6+2\Ent_\sigma(w^2)$ by relative entropy. This holds in the integrated Taylor formula too, by local integrability of the scalar logarithm along the segment (integrate the bounded positive part first and use Tonelli for the negative part). A segment through zero follows by homogeneity. Use the logarithmic energy bound and $\log(1+t)\le1+t/2$, and bound the potential from below by $-2k^2$. Integrating and using nonnegativity at the midpoint gives
\[
 4E_\sigma(u-v)\le C_*\|u-v\|_2^2+4(D_K(u)+D_K(v)).
\]
If all terms vanish, list minimizers have deficits tending to zero and distances at least $r-o(1)$. Retain just the coordinates with eigenvalues below $C_*$. In this fixed finite box successive bisection gives a subsequence Cauchy in those coordinates. The remaining squared distance is at most $E_\sigma(u-v)/C_*$, so the displayed estimate makes the subsequence Cauchy in $H^1$. By the entropy modulus its unit limit has zero deficit, contradicting Theorem~\ref{thm:main}. Thus a finite partial sum already works. The bisection is used only for positivity, with no unspecified minimum in the formula.
\end{proof}

\section{The leading stability constants}\label{app:sharp}
\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
We use the notation of Section~\ref{sec:stable} and Appendix~\ref{app:constant}. Write $\langle\,\cdot\,\rangle_a$ and $\norm{\cdot}_a$ for the mean and the $L^2$ norm under $e_a^2\sigma$.

\emph{Weak fields: reduction to a fitted field.} Let $u=k^2/n\to0$. All estimates are uniform in this limit. By the trial function of Section~\ref{sec:stable} we need only consider unit $g$ with $R>0$ and $D_K(g)\le9uR^2$. As in the part of Appendix~\ref{app:constant} on weak fields,
\[
 R^2\le\frac{2X}d+u,\qquad X\le D_0+n\sqrt{D_0},\qquad D_0\le D_K+u^2+2u\sqrt{D_0} .
\]
Substitution gives $\sqrt{D_0}=O(u)$ and $X=O(k^2)$. With the sign of positive mean, $\norm{g-1}_2=O(\sqrt u)$. We can again choose $a$ with $\abs a=O(k)$ so that $g$ and $e_a$ have proportional projections onto degrees zero and one. Write $g=e_a(m_0+w)$ with $\langle w\rangle_a=0$, $s=\norm w_a=O(\sqrt u)$ and $m_0=\sqrt{1-s^2}$. The projection of $we_a$ onto degrees at most one has norm $O(\sqrt u)s$.

\emph{The cost of the high degrees.} We claim that
\begin{equation}\label{eq:high}
 D_a(g)\ge(4-o(1))(n+1)s^2 .
\end{equation}
Fix a small $\eta>0$ and clip $w$ into $b$ and $v$ as in Appendix~\ref{app:constant}. As $s\to0$ the logarithm in the Jensen step there tends to $-\infty$, so for every fixed $\Lambda$ and all small $s$
\[
 D_a(g)\ge4E(b)-(4+4\eta)d\norm b_a^2+\Lambda d\norm v_a^2 .
\]
With $U=be_a$ and $Y=\int\abs{\nabla U}^2\ds$ the gap of degree two gives $Y\ge2n\bigl(\norm b_a^2-(O(\sqrt u)s+\norm v_a)^2\bigr)$, and the conjugation there gives $E(b)\ge(1-o(1))Y-o(n)\norm b_a^2$. Now $8n-4d=4(n+1)$ and $s^2\le(1+\eta)\norm b_a^2+(1+\eta^{-1})\norm v_a^2$. Choose $\Lambda$ large depending on $\eta$, let $u\to0$, and then $\eta\to0$.

\emph{The cost of changing the field.} Let $T,L,t,j,q,\theta$ be as in Appendix~\ref{app:constant}. Fourth moments give
\[
 Q:=\int q^2\ds=\frac2{n(n+2)}\Bigl(L^2-\frac{(t-j)^2}n\Bigr),\qquad L^2=(t-j)^2+2tj\sin^2\theta .
\]
Differentiation of the integral for $p$ gives $-p'=(1+o(1))/[n^2(n+2)]$ uniformly up to every fixed multiple of $k^2$. Hence the identity for $D_K(e_a)$ in Appendix~\ref{app:constant} becomes
\[
 D_K(e_a)=(1+o(1))\left(\frac{d(t-j)^2}{2n^2(n+2)}+\frac{tj\sin^2\theta}{n(n+2)}\right) .
\]
Moreover $\langle q^2\rangle_a=Q+o(L^2/n^2)$ by the Cauchy--Schwarz inequality, because $\norm q_4=O(L/n)$ and $\norm{e_a^2-1}_2=o(1)$. By \eqref{eq:J}
\[
 D_K(g)=D_a(g)+D_K(e_a)+\langle q\,(2m_0w+w^2-s^2)\rangle_a .
\]
The part quadratic in $w$ is $O(Ls^2)=o(n)s^2$, since $\norm q_\infty\le2L$ and $L=O(k^2)$. The linear part is at least $-2\langle q^2\rangle_a^{1/2}s$. For a small fixed $\epsilon>0$ keep $\epsilon ns^2$ from \eqref{eq:high} and complete the square with the rest. This subtracts $\frac{Q}{4(n+1)}$, up to a relative error $O(\epsilon)$ and an error $o(L^2/n^3)$. Since $d=n-1$,
\begin{equation}\label{eq:cancel}
 \frac{d(t-j)^2}{2n^2(n+2)}+\frac{tj\sin^2\theta}{n(n+2)}-\frac{Q}{4(n+1)}
 =\frac{dL^2+2tj\sin^2\theta}{2n(n+1)(n+2)} .
\end{equation}
Therefore
\[
 D_K(g)\ge\bigl(1-O(\epsilon)-o(1)\bigr)\frac{dL^2+2tj\sin^2\theta}{2n(n+1)(n+2)}+\epsilon ns^2 .
\]

\emph{The distance.} Let $\varrho=\min_\pm\abs{a\pm K}$. The derivative of $e_a$ in a unit direction has squared norm one quarter of a variance that is at most $\frac1n$, since $m'(y)\le m(y)/y\le\frac1n$. Hence $R\le s+\varrho/(2\sqrt n)$. We also need
\begin{equation}\label{eq:geometry}
 dL^2+2tj\sin^2\theta\ge\gamma_d\,k^2\varrho^2 .
\end{equation}
For fixed $\abs a$ the difference of the two sides is a concave function of $\abs{\cos\theta}$, so it is enough to consider the values $1$ and $0$. Let $x=\abs a/k$. At $1$ use $(x^2-1)^2\ge(x-1)^2$ and $\gamma_d\le d$. At $0$, with $y=x^2$, the claim is that $(d(1+y^2)+2y)/(1+y)\ge\gamma_d$ for $y\ge0$. The derivative of the left side is $d-2(d-1)/(1+y)^2$, so its minimum is at $y=y_d$. Finally
\[
 R^2\le(1+\epsilon)\frac{\varrho^2}{4n}+(1+\epsilon^{-1})s^2 .
\]
The term $\epsilon ns^2$ pays for the last one, because $k^2/n\to0$. Letting $\epsilon\to0$ after the limit gives the lower bound in the first part of \eqref{eq:sharp}.

\emph{Weak fields: the upper bound.} Choose $a$ orthogonal to $K$ with $\abs a^2=y_dk^2$, and normalize $e_a\bigl(1-\frac{q-\langle q\rangle_a}{4(n+1)}\bigr)$. The correction is uniformly $O(u)$, and its squared norm is $(1+o(1))Q/[16(n+1)^2]$. Write $\omega=-(q-\langle q\rangle_a)/[4(n+1)]$ for it and $V=\langle\omega^2\rangle_a$. Since $\abs{\nabla q}^2\le4\abs{T\xi}^2$, fourth moments give $\norm{\abs{\nabla q}^2}_2=O(L^2/n)$. With $-\Delta q=2nq$ and the Cauchy--Schwarz inequality, $\langle\abs{\nabla q}^2\rangle_a=2nQ+o(L^2/n)$, and $\langle q\rangle_a=o(L/n)$. Hence $E(\omega)=(2n+o(n))V$. Taylor's formula at one and $\langle\omega\rangle_a=0$ show that the entropy of $(1+\omega)^2/(1+V)$ under $e_a^2\sigma$ is $(2+o(1))V$. So the subtraction in \eqref{eq:cancel} is attained up to $o(L^2/n^2)$, and there is equality in \eqref{eq:geometry}. The correction has norm $o(k/\sqrt n)$, and $e_c=1+\frac12c\cdot\xi+O(u)$ in $L^2(\sigma)$ for $\abs c=O(k)$. Hence $R^2\sim\varrho^2/(4n)$.

\emph{Strong fields.} The upper bound is in Section~\ref{sec:stable}. For the lower bound take $k\to\infty$ at fixed $d$ and unit functions $g$ with $D_K(g)/R^2$ bounded, so that $D_K(g)$ is bounded. Suppose first that $R\to0$ along a subsequence. Use the clipping estimate at the nearer line, with an arbitrarily large $\Lambda$ as above. Here $(\int b)^2\le100R^2\norm v^2/\eta^2$, and the spectral gap tends to infinity. So $D_K(g)$ exceeds every fixed multiple of $\norm b^2+\norm v^2\ge R^2/2$, a contradiction.

Now let $R$ be bounded below, and split $g$ as in the part of Appendix~\ref{app:constant} on strong fields. Since $P=O(1/k)$,
\[
 D_K(g)\ge\sum_ip_iD_K(G_i)+2dH(p)-o(1) .
\]
Pass to a subsequence that realizes the lower limit and on which both masses converge. A piece $G_i$ with positive limiting mass has $D_K(G_i)\le C$, by the last inequality and since all terms are nonnegative. Reflect it, if necessary, so that its support lies in $z\ge-\frac12$. Then $D_0(G_i)$ and $k^2\int WG_i^2\ds$ are at most $C+2dk$, so the uniform energy estimate of Appendix~\ref{app:constant} bounds its uniform energy by $O(k)$ and its uniform entropy by $O(\log k)$. On this support $1-z\le2W$, so $k\int(1-z)G_i^2\ds=O(1)$. With $\log Z(k)\le k$ its energy in tilted variables is $O(\log k)$. The gap is of order at least $k$. So $G_i$ is within $o(1)$ of one of the normalized functions on the line of its own pole, up to sign.

Pieces of vanishing mass contribute $o(1)$ in norm, $\norm{g-g_+-g_-}_2\le\sqrt P$, and $\int e_Ke_{-K}\ds=1/Z(k)\to0$. Hence the squared projections of $g$ onto the two lines are $p_i+o(1)$, and $R^2=\min_ip_i+o(1)$. As $H$ is concave, $H(p)\ge2\log2\,\min_ip_i$ on $p_++p_-=1$. Since $R$ is bounded below, $\liminf D_K(g)/R^2\ge4d\log2$.
\end{proof}

\section{Interaction examples}\label{app:examples}
\emph{A cycle with a signed perturbation.} Let $H_0=0$, and add a multiple of the identity to $S$ so that its smallest eigenvalue is $0$. If the new matrix is not zero and has a constant diagonal, \cite[Theorem~5]{AKV} has a larger range than the proposition. Let $\eta\in(0,1]$ be the quotient of the diagonal entry and the largest eigenvalue. The condition is that this eigenvalue is less than $\tau n$, where
\[
 \tau=\frac{\big((1+x)/(1-x)\big)^{2x}-1}{\eta},\qquad x=\sqrt{\frac{\eta}{4+\eta}},
\]
and $1\le\tau\le1.366$. (With $y=x^2$ we have $4y\tau=\exp\bigl(\sum_{j\ge1}(\frac4{2j-1}-\frac1j)y^j\bigr)-1+y$. The coefficients of positive degree are positive, so after division by $4y$ the threshold increases from $1$. At $\eta=1$ it equals $\exp(4\operatorname{artanh}(1/\sqrt5)/\sqrt5)-1\approx1.365094$.)

Now let $N=4^m$ with $m\ge1$, and let $H_0$ be the pair interaction on a cycle with couplings $\frac38n$, so that $b=\frac34n$. Let $\mathsf H$ be the $m$-fold tensor power of the $4\times4$ matrix with $-1$ on the diagonal and $1$ elsewhere. It has entries $\pm1$, constant diagonal, and the eigenvalues $\pm\sqrt N$. For $S$ take $u\,\mathsf H$ without its diagonal, with $u=\frac n{32\sqrt N}$. Then $\omega=\frac n{16}$ and $b+\omega=\frac{13}{16}n$, so the proposition applies for every $m$. Let $\mathsf J$ be the matrix of the whole interaction. Each row has $N-3$ noncycle entries of modulus $u$ off the diagonal, and its two cycle entries each change in modulus by at most $u$. The sums of the rows of $(\abs{\mathsf J_{ij}})$ lie between $b+(N-5)u$ and $b+(N-1)u$, and the constant vector and maximum row sum give the same bounds on $\norm{\abs{\mathsf J}}$. It is less than $n$ for $N\le64$ and larger than $n$ for $N\ge256$. Testing on the two extremal cycle vectors loses at most the spectral width of $S$. The even cycle has eigenvalues $\pm b$, so the spectrum of $\mathsf J$ has at least the width $2b-\omega=\frac{23}{16}n>1.366\,n$. For $N\ge256$ the direct norm test and the two spectral tests just described fail on this full matrix.

\begin{proof}[Proof of the table bounds]
The norm of a symmetric matrix with nonnegative entries is at most its largest row sum. This gives the first line.

Identify $\mathrm{SU}(2)$ with the unit quaternions. Then $\frac12\operatorname{Re}\operatorname{Tr}U_p$ is the real part of a product of four of them, or of their conjugates, so it is linear in each link, and $n=4$. Multiplication by a unit quaternion and conjugation do not change lengths. Two distinct links of a free box lie together in at most one elementary plaquette. Thus the map from one link of a plaquette to the linear function on another is $\beta$ times an orthogonal map, and $B_{ij}=\beta$ if the links $i\ne j$ share a plaquette, and $0$ otherwise. A link lies in at most six plaquettes, each with three other links, and $b\le18\beta$.

For the last line we use the straight-line forest of Bhattacharjee and Bhattacharya \cite[Lemmas~7 and~8]{BhBb}, which is also described by a parity rule in \cite[(10.3) and Proposition~10.4]{Mihajlovic}. For $x\in\mathbb Z^4$ let $\varepsilon_i=(-1)^{x_i}$. The link from $x$ in direction $i$ belongs to the forest if
\begin{equation}\label{eq:forest}
\begin{array}{ll}
 i=1:\ \varepsilon_2=\varepsilon_3=\varepsilon_4,\qquad& i=2:\ \varepsilon_1=\varepsilon_3=-\varepsilon_4,\\
 i=3:\ \varepsilon_1=\varepsilon_4=-\varepsilon_2,\qquad& i=4:\ \varepsilon_1=\varepsilon_2=-\varepsilon_3 .
\end{array}
\end{equation}
The condition for $i$ does not contain $\varepsilon_i$, so with one link the forest contains the whole straight line through it. No two of the four conditions hold together. Thus these lines do not meet, and the forest contains no cycle. A plaquette in the directions $i,j$ has two links in direction $i$, for the two values of $\varepsilon_j$, and two in direction $j$, for the two values of $\varepsilon_i$. Let $k,l$ be the other two directions. The conditions for $i$ and $j$ both prescribe the product $\varepsilon_k\varepsilon_l$, with opposite signs. So exactly one of them can hold for given $\varepsilon_k,\varepsilon_l$, and it then fixes the sign of the remaining variable. Hence exactly one link of every plaquette belongs to the forest.

Restrict the forest to the box. With root value $g_r=1$, set $g_y=g_xU_{xy}$ along each oriented tree edge away from the root, using $U_{yx}=U_{xy}^{-1}$. Then $g_xU_{xy}g_y^{-1}=1$ there and each plaquette holonomy changes by conjugation. Given the links of the forest, it multiplies each remaining link from the left and the right by fixed elements, and this preserves the product of the Haar measures of the remaining links. Thus the transformed remaining links are independent of the forest, and their law is the one with $1$ on the forest. To this law we may add linear fields.

The reduction to the last row assumes no original external fields. The second row allows them. Each remaining link has at most six plaquettes with two partners each, and $b\le12\beta$.
\end{proof}

\end{document}